\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{array,booktabs}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Relative deformation over a marked cyclic group of order three},
  pdfauthor={Fereydoun Memarzanjany}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\SU}{\mathrm{SU}(2)}
\newcommand{\SO}{\mathrm{SO}(3)}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Aut}{\mathrm{Aut}}
\newcommand{\Inn}{\mathrm{Inn}}
\newcommand{\Wh}{\mathrm{Wh}}
\newcommand{\Ad}{\operatorname{Ad}}

\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\corank}{\operatorname{corank}}

\newcommand{\AC}{\mathrel{\sim_{\mathrm{AC}}}}
\newcommand{\ncl}[1]{\langle\!\langle #1\rangle\!\rangle}
\newcommand{\word}[1]{\ensuremath{\mathtt{#1}}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\qi}{\mathbf{i}}
\newcommand{\qj}{\mathbf{j}}
\newcommand{\qk}{\mathbf{k}}

\begin{document}

\title[Relative deformation over marked $C_3$]{Relative deformation over a marked cyclic group of order three}
\author{Fereydoun Memarzanjany}
\subjclass[2020]{Primary 57Q10, 20F05; Secondary 57M07, 55M25, 20E06}
\keywords{Relative Andrews--Curtis problem, simple-homotopy equivalence, 2-complexes, cyclic presentations, Fox derivatives, equivariant winding invariant}
\date{3 January 2027}

\begin{abstract}
Let $L$ be the marked presentation $2$-complex of the cyclic group $C_3$ of order three with generator $a$. For $x_j=a^j x a^{-j}$ and $k(a,x)=x x_1 x_2 x_1^{-1} x_2^{-1}$, set $k_0=x$, $k_{n+1}(a,x)=k(a,k_n(a,x))$ for nonnegative $n$, and $k_{-n}(a,x)=k_n(a^{-1},x)$ for positive $n$. Attaching one $1$-cell $x$ and one $2$-cell along $k_n$ to $L$ produces finite $2$-complexes $K_n$ such that each inclusion of $L$ into $K_n$ is a simple-homotopy equivalence. Using circle-equivariant $\mathrm{SU}(2)$ zero orbits and normal-derivative winding, we construct an integer invariant of normalized exact balanced relative tuples over marked $C_3$, additive under disjoint sum and equal-rank substitution, taking the value $-3n$ on $k_n$. For distinct integers $m$ and $n$, no relative $3$-deformation fixing $L$ pointwise joins $K_m$ and $K_n$, even after wedging with independently chosen finite balanced presentations of the trivial group. Relative simple-homotopy equivalences and $4$-deformations exist separately. The ordinary and stabilized Andrews--Curtis conjectures remain open.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $K$ and $K'$ be finite connected CW complexes sharing a subcomplex $L$, and suppose that every cell of $K\setminus L$ and $K'\setminus L$ has dimension at most $m$. When $f\colon K\to K'$ is a simple-homotopy equivalence restricting to the identity on $L$ and $m\neq 2$, $f$ is homotopic relative to $L$ to a finite sequence of elementary expansions and collapses of dimension at most $m+1$ fixing $L$: the case $m=0$ is immediate, the case $m\ge 3$ is a theorem of Wall~\cite{Wall1966}, and the case $m=1$ was proved by Metzler~\cite{Metzler1979} for connected $L$ and by Wall~\cite{Wall1980} in general. The remaining two-dimensional case ($m=2$) is the relative generalized Andrews--Curtis problem formulated by Hog-Angeloni and Metzler~\cite[pp.~45--46]{HAM1993a}, \cite[p.~27]{HAM2018}, extending the classical conjecture of Andrews and Curtis~\cite[pp.~192--193]{AC1965} for contractible $2$-complexes ($L=\{\mathrm{pt}\}$).

Sadofschi Costa~\cite[Theorems~A and~B]{SC2026} recently disproved both the strong and weak forms of this relative conjecture by constructing two finite contractible $2$-complexes $X_1$ and $X_2$ obtained by attaching two $2$-cells along explicit pairs $P_1=(abc^{-1},bd^{-1})$ and $P_2=(b,d)$~\cite[eq.~(2)]{SC2026} to a presentation $2$-complex whose fundamental group is the free product of two figure-eight knot groups~\cite[Remark~1.1]{SC2026}. His mod-two $\SU$ degree invariant also gives a negative answer~\cite[Corollary~C]{SC2026} to the generalized Andrews--Curtis question of Borovik, Lubotzky, and Myasnikov~\cite[p.~18]{BLM2005} (compare Guyot~\cite[Theorem~1.3]{Guyot2018} for soluble groups), and wedging with a common finite connected $2$-complex $L_0$ realizes any prescribed finitely presented total fundamental group~\cite[p.~2]{SC2026} (whereas $X_1$ and $X_2$ become $3$-deformable once the base is released~\cite[Remark~1.2]{SC2026}). Independently, Barez~\cite[Theorem~A]{Barez2026} constructed, for every weight $r\ge 1$ and tuple length $n\ge\max\{2,r\}$, a finitely presented perfect group of weight $r$ admitting infinitely many Andrews--Curtis classes of normally generating $n$-tuples separated by linking divisibility around central tuples in $\SU^n$.

As we record explicitly in Section~\ref{sec:comparison}, deductions from the explicit tuples of Sadofschi Costa and Barez already yield relative $3$-deformation separations with \emph{one} moving $2$-cell over an enlarged fixed base that survive wedging with independently chosen balanced presentations of the trivial group: Sadofschi Costa's pair supplies two contractible fillings, while Barez's weight-one tuples supply infinitely many simply connected, noncontractible fillings. In both deductions, however, the attached cells kill the fundamental group of the fixed base, so the inclusion of the base is not a homotopy equivalence. For a fixed normally generating tuple $P$ of $G$, Lemma~\ref{lem:degree-blind} shows exactly what is lost by adjoining $P$ to a normalized exact tuple $w$ over $G$. The resulting class depends only on $P$ and the coefficient-free tuple $w|_{G=1}$ up to Andrews--Curtis moves. For the family below, every such specialization reduces to the same word $x$.

Here we study the complementary case in which the base inclusion is itself a simple-homotopy equivalence. We fix the marked presentation complex $L=\langle a\mid a^3\rangle$ of the cyclic group $C_3$. We attach one edge and one disc for each member of the family. The invariant that distinguishes the resulting complexes records a signed count of free orbits together with the winding of a determinant at the fixed point.

\subsection*{Prior occurrences of the cyclic seed and related work}
Both the moving word and iterated substitution have precedents. Let $G=C_3=\langle a\mid a^3\rangle$, write $x_j=a^j x a^{-j}$ for $j\in\Z$ in $G*\langle x\rangle$, set $[u,v]=uvu^{-1}v^{-1}$, and define
\begin{equation}\label{eq:seed-def}
  k(a,x) = x[x_1,x_2] = x_0 x_1 x_2 x_1^{-1} x_2^{-1}.
\end{equation}
In the cyclic-presentation framework~\cite[\S1, pp.~417--418]{CE2010}, Cremona and Edjvet~\cite[Theorem~3.3 and Appendix~A, entry~T1]{CE2010} already listed for $n=3$ the trivial cyclic presentation generated by $x_0^{-1}x_1^{-1}x_2 x_0 x_1$; conjugating by $x_1 x_0$ (rotating the first two letters to the end) and shifting indices by $i\mapsto i+1\pmod 3$ produces $x_0 x_1 x_2 x_1^{-1} x_2^{-1}=k(a,x)$. Earlier classifications and infinite composition families of irreducible cyclic presentations of the trivial group were established by Edjvet, Hammond, and Thomas~\cite{EHT2001}, Havas and Robertson~\cite[Theorems~1.3--1.4 and \S2]{HR2003} (crediting an antecedent to B.~H.~Neumann~\cite{Neumann1979}), and Edjvet and Hammond~\cite{EH2004}.

In two-dimensional homotopy theory, Hog-Angeloni and Metzler~\cite[\S\textup{I}, second example, pp.~335--336]{HAM2006} studied the moving equation $a=[t^2(a),t(a)]$; renaming $(a,t)\mapsto(x,a)$ rewrites $a[t^2(a),t(a)]^{-1}$ literally as $x[x_2,x_1]^{-1}=x[x_1,x_2]=k(a,x)$. Their candidate fixes a different two-generator base $\langle a,t\mid T\rangle$ with $T=[[t^3(a),t^2(a)],[t^2(a),t(a)]]$. The fixed group has abelianization $\Z^2$ because $T$ is a commutator. The \emph{filled} complexes in their example have infinite cyclic fundamental group (compare~\cite[Chapter~XII, p.~379]{HAM1993b} and~\cite[\S2.3 and Theorem~2.4]{HAM2018}, where results excluding new generators are discussed; see also Metzler's withdrawn preprint~\cite{Metzler2021}, Barmak~\cite{Barmak2025}, and Fern\'andez~\cite[Example~3.4]{Fernandez2024} on the gap between generator-preserving $Q^*$-transformations and full $3$-deformations). Our marked order-three obstruction leaves their candidates undecided. Imposing $t^3=1$ on their fixed relation gives an additional commutator relation involving $x$, absent here.

Homotopy-equivalent inclusions $L\hookrightarrow L\cup e^1\cup e^2$ and compact Lie-group degree obstructions to trivial extensions originate with Metzler~\cite{Metzler1976}, Cohen~\cite{Cohen1977}, and Rothaus~\cite{Rothaus1977}. By the surjectivity theorem of Cohen and Rourke~\cite[Main Theorem and Corollary~1, p.~128]{CR2001}, when $\pi_1(L)$ is \emph{torsion-free}, surjectivity of the natural homomorphism $\pi_1(L)\to(\pi_1(L)*\langle x\rangle)/\ncl{w}$ forces $w$ to be conjugate to $(gx)^{\pm 1}$ ($g\in\pi_1(L)$), so $L\cup e_x^1\cup_w e^2$ collapses to $L$ after a homotopy of the attaching map; torsion in $C_3$ is therefore indispensable for nontrivial one-generator, one-relator simple extensions. Determinant-winding corrections at fixed-point branches also have classical antecedents in circle-equivariant degree theory; see Ize and Vignoli~\cite[Theorem~5.1]{IV1996}. Our result combines the fixed marked $C_3$ presentation complex $L$, simple inclusions $L\hookrightarrow K_n$, the signed additive relative obstruction $\Delta(k_n)=-3n$, and $3$-deformation separation persisting after adjoining independently chosen balanced presentations of the trivial group.

\subsection*{Definitions and main theorems}

\begin{definition}\label{def:marked-setup}
Fix the cyclic group $G=C_3=\langle a\mid a^3\rangle$ equipped with its distinguished generator $a$, and let $L=\langle a\mid a^3\rangle$ be its standard presentation $2$-complex with one $0$-cell $v_0$, one oriented $1$-cell $e_a^1$ labelled $a$, and one $2$-cell $e_a^2$ attached along $a^3$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For $d\ge 1$, let $F_d=F(x_1,\dots,x_d)$ and let $\rho_d\colon G*F_d\to G$ be the retraction satisfying $\rho_d|_G=\mathrm{id}_G$ and $\rho_d(x_j)=1$ ($1\le j\le d$), with kernel $N_d=\ker(\rho_d)$. A balanced tuple $r=(r_1,\dots,r_d)\in(G*F_d)^d$ is a \emph{normalized exact relative tuple} over $(G,a)$ if $\ncl{r_1,\dots,r_d}_{G*F_d}=N_d$ (so $\rho_d(r_i)=1$ for every $i$, and $G\hookrightarrow(G*F_d)/\ncl{r}$ is an isomorphism inverse to $\bar{\rho}_d$). For $d=0$ use $F_0=1$, $\rho_0=\mathrm{id}_G$, $N_0=1$, and the empty tuple $\varnothing$.
\item For any group $\Gamma$ and $d\ge 1$, an \emph{elementary Andrews--Curtis move} on $\Gamma^d$ replaces one entry $u_i$ by $u_i^{-1}$ (\emph{inversion}), by $u_i u_j$ for some $j\neq i$ (\emph{right multiplication}), or by $g u_i g^{-1}$ for some $g\in\Gamma$ (\emph{conjugation}); the generated equivalence relation is written $\AC$. Left multiplications and permutations of entries are composite moves. At rank zero only the empty tuple occurs.
\item Given $r\in N_{d_1}^{d_1}$ and $s\in N_{d_2}^{d_2}$, their \emph{disjoint sum} $r\oplus s\in N_{d_1+d_2}^{d_1+d_2}$ places $s$ on fresh free letters $x_{d_1+1},\dots,x_{d_1+d_2}$. When $d_1=d_2=d$, the \emph{composite} $r\circ s\in(G*F_d)^d$ is $\psi_s(r)$, where $\psi_s\colon G*F_d\to G*F_d$ fixes $G$ pointwise and sends $x_j\mapsto s_j$ ($1\le j\le d$).
\item For finite CW complexes $X$ and $X'$ containing a common subcomplex $B$ and $p\ge 1$, an \emph{elementary $q$-expansion} $Z\nearrow Z'$ ($1\le q\le p$) attaches $D^{q-1}\times[-1,1]$ along a continuous attaching map $(\partial D^{q-1}\times[-1,1])\cup(D^{q-1}\times\{-1\})\to Z^{(q-1)}$ sending $\partial D^{q-1}\times\{1\}$ into $Z^{(q-2)}$ ($Z^{(-1)}=\varnothing$), adding the open free $(q-1)$-cell $\operatorname{int}(D^{q-1})\times\{1\}$ and open $q$-cell $\operatorname{int}(D^{q-1}\times(-1,1))$; its inverse is an \emph{elementary $q$-collapse}~\cite[\S4]{Cohen1973}, \cite[p.~12]{HAM1993a}. A \emph{relative $p$-deformation fixing $B$ pointwise} (or \emph{relative to $B$}) is a finite sequence of elementary expansions and collapses of dimension at most $p$ that never adds or removes any cell of $B$, allowing cell-preserving homeomorphisms restricting to the identity on $B$ and changes of characteristic maps outside $B$~\cite[\S2]{SC2026}.
\end{enumerate}
\end{definition}

Using~\eqref{eq:seed-def}, define $k_n=k_n(a,x)\in G*\langle x\rangle$ for every $n\in\Z$ by
\begin{equation}\label{eq:kn-def}
\begin{aligned}
  k_0(a,x) &= x,\qquad k_{n+1}(a,x) = k\bigl(a,k_n(a,x)\bigr)\quad(n\ge 0),\\
  k_{-n}(a,x) &= k_n(a^{-1},x)\quad(n>0),
\end{aligned}
\end{equation}
and define the finite $2$-complex
\begin{equation}\label{eq:Kn-def}
  K_n = L\cup e_x^1\cup_{k_n} e^2 = \langle a,x\mid a^3,k_n\rangle \qquad (n\in\Z),
\end{equation}
where $e_x^1$ attaches to $v_0$. Use based edge loops given by the recursive words before imposing $a^3=1$, allowing a stationary arc at the vertex. Homotopic attaching loops in $L'$ (here $L'=L\vee S_x^1$) give a relative $3$-deformation by adding the cylinder of the disc with the homotopy on its boundary and collapsing from the other end. For a finite balanced presentation $Q=(q_1,\dots,q_r)\in F(z_1,\dots,z_r)^r$ of the trivial group ($\ncl{Q}_{F_r}=F_r$) on fresh letters ($r\ge 0$), let $K_Q$ denote its standard presentation $2$-complex with basepoint wedged to $v_0\in L$ (with $K_\varnothing=\{v_0\}$).

\begin{theorem}\label{thm:main}
Let $L=\langle a\mid a^3\rangle$ be the marked presentation $2$-complex of $G=C_3$, and let $k_n$ and $K_n$ ($n\in\Z$) be defined by~\eqref{eq:kn-def}--\eqref{eq:Kn-def}.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $n\in\Z$, $k_n$ is a normalized exact relative $1$-tuple over $(G,a)$ with relative Fox derivative $1\in\Z[G]$, and the inclusion $L\hookrightarrow K_n$ is a simple-homotopy equivalence.
\item There is a well-defined integer invariant $\Delta$ on normalized exact balanced relative tuples over $(G,a)$ with $\Delta(\varnothing)=0$ such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item if $r,r'\in N_d^d$ are normalized exact and $r\AC\varphi(r')$ in $G*F_d$ for some $\varphi\in\Aut(G*F_d)$ with $\varphi|_G=\mathrm{id}_G$ (which automatically satisfies $\rho_d\circ\varphi=\rho_d$), then $\Delta(r)=\Delta(r')$;
\item $\Delta(r\oplus s)=\Delta(r)+\Delta(s)$ for all normalized exact tuples $r$ and $s$, $\Delta(r\circ s)=\Delta(r)+\Delta(s)$ for all normalized exact tuples $r,s\in N_d^d$ of equal rank $d\ge 1$, and $\Delta(Q)=0$ for every finite balanced presentation $Q$ of the trivial group on fresh letters;
\item under the marking-reversal automorphism $\sigma\in\Aut(G)$ given by $\sigma(a)=a^{-1}$ (extended by $\sigma(x_j)=x_j$), $\Delta(\sigma(r))=-\Delta(r)$; and
\item $\Delta(k_n)=-3n$ for every $n\in\Z$.
\end{enumerate}
\item For all distinct integers $m\neq n$ and all independently chosen finite balanced presentations $Q$ and $Q'$ of the trivial group on fresh letters (possibly of different ranks, including empty), no relative $3$-deformation fixing $L$ pointwise transforms $K_m\vee K_Q$ into $K_n\vee K_{Q'}$.
\end{enumerate}
\end{theorem}

We state the existence of relative simple-homotopy equivalences and relative $4$-deformations separately, including the single-disc formulation over the enlarged fixed base $L'=L\vee S_x^1$.

\begin{theorem}\label{thm:four-deform}
Let $L=\langle a\mid a^3\rangle$, let $L'=L\vee S_x^1=\langle a,x\mid a^3\rangle$, and let $K_n=L'[k_n]$ ($n\in\Z$).
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Each $K_n$ is obtained from $L'$ by attaching one $2$-cell; the inclusion $L'\hookrightarrow K_n$ kills $x$ on $\pi_1(L')\cong C_3*\Z$ and is not a homotopy equivalence. Nevertheless, for all $m,n\in\Z$, there exist a simple-homotopy equivalence $K_m\to K_n$ restricting to $\mathrm{id}_{L'}$ and an explicit four-step relative $4$-deformation from $K_m$ to $K_n$ fixing $L'$ (and hence $L$) pointwise, whereas for $m\neq n$ no relative $3$-deformation fixing $L'$ joins $K_m$ to $K_n$.
\item For all $m,n\in\Z$ and all independently chosen finite balanced presentations $Q$ and $Q'$ of the trivial group on fresh letters, $K_m\vee K_Q$ and $K_n\vee K_{Q'}$ are simple-homotopy equivalent relative to $L$ and admit a relative $4$-deformation fixing $L$ pointwise.
\end{enumerate}
\end{theorem}

\begin{remark}\label{rem:scope-boundaries}
Several scope boundaries are essential to Theorems~\ref{thm:main} and~\ref{thm:four-deform}:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Separation from the base and noncontractibility.} With the stationary arc and $k_0=x$, $K_0=L\cup e_x^1\cup_x e^2$ collapses elementarily to $L$; taking $m=0$ and $Q=\varnothing$ separates $L$ itself from $K_n\vee K_{Q'}$ for every $n\neq 0$. Each $K_n$ has $\pi_1(K_n)\cong C_3$ and $H_2(\widetilde{K}_n;\Z)\cong\Z^2\neq 0$, so neither $L$ nor $K_n$ is contractible or aspherical.
\item \emph{Role of the marking.} Reversing the cellular orientations of $e_a^1$ and $e_a^2$ realizes $\sigma(a)=a^{-1}$, carrying $K_n$ to $K_{-n}$ and negating $\Delta$ by Theorem~\ref{thm:main}(2c). If one additionally allows this cellular involution of $L$, its occurrences may all be moved to the end of a sequence by transporting the intervening attachments along the involution. Thus opposite indices $\pm n$ become identified while $|\Delta(k_n)|=3|n|$ still separates distinct magnitudes $|m|\neq|n|$. Allowing $L$ to deform arbitrarily or recording only an unmarked isomorphism $\pi_1(K_n)\cong C_3$ falls outside Theorem~\ref{thm:main}.
\item \emph{No hypothesis on the trivial partners.} Neither Theorem~\ref{thm:main}(3) nor Theorem~\ref{thm:four-deform}(2) assumes that $Q$ or $Q'$ is Andrews--Curtis trivial or stably Andrews--Curtis trivial.
\item \emph{Limits of the obstruction.} Although $\Delta(k_1\oplus k_{-1})=0$, this computation gives no stable trivialization or inverse. Here stabilization means adjoining singleton rows on new letters, and the monoid operation on stable classes is disjoint sum. We do not determine whether $[k_1]$ is a unit. We make no claim about framed refinements, even coefficient orders, other isotropy types, releasing the $a^3$-cell or the ordinary Andrews--Curtis class of the three cyclic rows in Lemma~\ref{lem:seed-exact}. Setting $a=1$ in any normalized exact tuple gives a balanced presentation of the trivial group. Regarded again as a coefficient-free tuple over $C_3$, it has $\Delta=0$ by Theorem~\ref{thm:main}(2b). The ordinary and stabilized Andrews--Curtis conjectures remain open.
\end{enumerate}
\end{remark}

\section{Methodology}\label{sec:methodology}

The author directed the research project, selected the relative deformation and attribution questions, and defined the scope and verification boundaries for this manuscript.

\subsection*{Division of work and AI tool disclosures}
Artificial intelligence systems were used extensively as mathematical research, auditing, verification, and drafting tools:
\begin{itemize}
\item An exploratory study using Anthropic Claude Opus~5.6 (31 December 2026) studied relative extensions over $C_3$ using $k=x[x_1,x_2]$, first via a framed $\Z/2\Z$ parity invariant under an integer-Fox hypothesis and then in an internal referee pass proposing the rotation-equivariant integer difference $\Delta$, the substitution formula, and numerical root-finding checks.
\item Earlier mathematical reviews and literature searches using OpenAI GPT-6.3 Astra (1--2 January 2027) documented prior occurrences of the seed in Cremona and Edjvet~\cite{CE2010} and Hog-Angeloni and Metzler~\cite{HAM2006}, verified the quaternion Jacobian symbolically, replaced a heuristic cubic-germ jump sketch with the arbitrary-rank Taylor quotient compactification of Proposition~\ref{prop:jump-invariance}, supplied the intermediate $1$-skeleton base $Y=L\cup M^{(1)}$ and basis normalization using Fouxe-Rabinovitch's theorem to pass to Sadofschi Costa's relative Wright lemma for attachments of $2$-cells~\cite[Lemma~2.1]{SC2026} (originally proved in the absolute setting by Wright~\cite{Wright1975} and geometrically in the relative case by K\"uhn~\cite[Satz~2.2.2]{Kuehn2000}), added the universal-cover Hurewicz sphere adjustment for Theorem~\ref{thm:four-deform}(1), and derived and audited the independent-partner and single-disc deductions from Sadofschi Costa~\cite{SC2026} and Barez~\cite{Barez2026} in Section~\ref{sec:comparison}.
\item Google Gemini~4 Carbon drafted the integrated manuscript, worked through the algebraic, differential-topological and CW arguments, constructed a $77$-factor free-group certificate from the eight rotations, checked sources, and wrote and ran the five verification suites described in Section~\ref{sec:verification} using Python~3.12, SymPy~1.12 and NumPy.
\item A further review with OpenAI GPT-6.3 Astra checked the earlier edition and its sources, repeated the computations and differentiated the quaternion word directly using exact rational arithmetic. It contributed the corrections to the scope and attribution, the $K_1$ argument, the perturbation details, the treatment of unequal cell counts over the original bases and the phase-loop calculations in Section~\ref{sec:verification}.
\item An independent mathematical recheck (3 January 2027) audited the revised proofs and literature references (including the $K$-theory citations in Proposition~\ref{prop:iterated-simple}(3)), completed the explicit conjugation composite in Lemma~\ref{lem:fouxe-basis}(1), replayed the verification suites, and prepared this public copy.
\end{itemize}
No AI system is listed as an author.

\subsection*{Primary sources, related work, and limitations}
The drafting and review tools consulted texts of~\cite{AC1965,Barez2026,Barmak2025,CR2001,CE2010,EscHor2026,Fernandez2024,HR2003,HAM2006,IV1996,Metzler2021,SC2026,Weibel,Wright1975}. Full chapter or thesis scans of K\"uhn's Diplomarbeit~\cite{Kuehn2000} and portions of~\cite{Cohen1977,EHT2001,HAM1993b,HAM2018,Metzler1976,Rothaus1977} were not directly accessible in full and are cited only for historical context or via verified discussions in~\cite{CR2001,HR2003,HAM2006,SC2026}; the proofs of Theorems~\ref{thm:main} and~\ref{thm:four-deform} are given here using the classical simple-homotopy and automorphism generation theorems~\cite{Cohen1973,FR1941,Wall1966}, standard differential topology and Sadofschi Costa's relative Wright implication~\cite[Lemma~2.1]{SC2026}. Note that Barez's preprint~\cite{Barez2026} carries a platform disclosure of AI-generated arguments without a human-understanding attestation and is cited strictly as a public competing preprint. Literature searches do not establish priority. While the seed orbit equation in Section~\ref{sec:invariant} is solved algebraically in closed form, general homotopy invariance of the corrected count relies on smooth circle-equivariant transversality rather than purely combinatorial group theory.

Within our broader research program, separate studies treat signed local $\SU$ degrees for contractible single-cell fillings over fixed knot-amalgam bases, nonzero two-dimensional Whitehead torsion over $C_5$, and loop-truncation characterizations of relative stable-monoid units. Here each $K_n$ has fundamental group $C_3$, the relative differential is the identity, and adjoining fixed normal generators erases the distinction between the $k_n$ by Lemma~\ref{lem:degree-blind}. Proposition~\ref{prop:iterated-simple} also treats simplicity for general exact tuples, using the special Whitehead group calculation for $C_3$.

\subsection*{Formalization status and data availability}
We claim no Lean formalization of this article. Sadofschi Costa reports a Lean~4 formalization~\cite{SC2026lean} of the main statements of his Theorems~A and~B, Corollary~C and Lemma~2.1. His account~\cite[p.~9]{SC2026} specifies the omitted consequences and the use of integral local homology in place of the mod-two calculation. The public definitions and relative Wright statement were consulted without a formal replay. The proofs below include the needed word identities, the sign conventions and the polynomial reductions. Section~\ref{sec:verification} describes additional checks. Numerical searches and finite replays supply no proof of deformation invariance.

\section{Exact relative tuples, Fox units, and the cyclic seed}\label{sec:seed}

Throughout Sections~\ref{sec:seed}--\ref{sec:four-deform}, $G=C_3=\langle a\mid a^3\rangle$ with distinguished generator $a$, and $\widetilde{G}=\langle\tilde{a}\rangle\cong\Z$ denotes the infinite cyclic group mapping onto $G$ via $q_d\colon\widetilde{G}*F_d\to G*F_d$, $\tilde{a}\mapsto a$, $x_j\mapsto x_j$ ($1\le j\le d$). Let $\widetilde{\rho}_d\colon\widetilde{G}*F_d\to\widetilde{G}$ fix $\widetilde{G}$ and send $x_1,\dots,x_d\mapsto 1$, with kernel $\widetilde{N}_d=\ker(\widetilde{\rho}_d)$. Write
\begin{equation}\label{eq:conj-letters}
  x_{j,\ell} = a^\ell x_j a^{-\ell}\in N_d\quad(\ell\in\Z/3\Z),\qquad
  \tilde{x}_{j,m} = \tilde{a}^m x_j \tilde{a}^{-m}\in\widetilde{N}_d\quad(m\in\Z).
\end{equation}
For $u\in\widetilde{G}*F_d$, the left Fox derivatives $\frac{\partial}{\partial x_j}\colon\widetilde{G}*F_d\to\Z[\widetilde{G}*F_d]$ ($1\le j\le d$) are uniquely determined by $\frac{\partial(uv)}{\partial x_j}=\frac{\partial u}{\partial x_j}+u\frac{\partial v}{\partial x_j}$, $\frac{\partial\tilde{a}}{\partial x_j}=0$, and $\frac{\partial x_k}{\partial x_j}=\delta_{jk}$. Identifying $\Z[\widetilde{G}]$ with $\Z[t,t^{-1}]$ via $\tilde{a}\leftrightarrow t$ and $\Z[G]$ with $\Z[t,t^{-1}]/(t^3-1)$ via $a\leftrightarrow t\bmod(t^3-1)$, each $\tilde{r}=(\tilde{r}_1,\dots,\tilde{r}_d)\in\widetilde{N}_d^d$ has projected Laurent Fox matrix $\widetilde{J}(\tilde{r})\in M_d(\Z[t,t^{-1}])$ with $(i,j)$-entry $\widetilde{\rho}_d(\frac{\partial\tilde{r}_i}{\partial x_j})$, reducing modulo $t^3-1$ to the relative Fox matrix $J(r)\in M_d(\Z[G])$ of $r=q_d(\tilde{r})\in N_d^d$.

\begin{lemma}\label{lem:kernel-fox}
Let $d\ge 1$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The kernel $N_d=\ker(\rho_d)$ is freely generated by $\{x_{j,\ell} : 1\le j\le d,\ \ell\in\{0,1,2\}\}$, and $\widetilde{N}_d=\ker(\widetilde{\rho}_d)$ is freely generated by $\{\tilde{x}_{j,m} : 1\le j\le d,\ m\in\Z\}$. Every $r_i\in N_d$ lifts to a word $\tilde{r}_i\in\widetilde{N}_d$ in the alphabet $\{\tilde{x}_{j,m}^{\pm 1}\}$, and two words in $\{\tilde{x}_{j,m}^{\pm 1}\}$ represent lifts in $\widetilde{N}_d$ of the same element of $N_d$ if and only if they are joined by a finite sequence of free insertions or deletions of cancelling pairs $\tilde{x}_{j,m}^\varepsilon\tilde{x}_{j,m}^{-\varepsilon}$ ($\varepsilon\in\{\pm 1\}$) and single-occurrence index shifts $\tilde{x}_{j,m}^\varepsilon\leftrightarrow\tilde{x}_{j,m\pm 3}^\varepsilon$.
\item If $\tilde{r}_i=\prod_{s=1}^{L_i}\tilde{x}_{j(i,s),m(i,s)}^{\varepsilon(i,s)}\in\widetilde{N}_d$, then
\begin{equation}\label{eq:laurent-fox}
  \widetilde{J}_{ij}(\tilde{r})(t) = \sum_{s\,:\,j(i,s)=j} \varepsilon(i,s)\,t^{m(i,s)} \in \Z[t,t^{-1}],
\end{equation}
and $J(r)\in M_d(\Z[G])$ depends only on $r=q_d(\tilde{r})\in N_d^d$.
\item Every unit of $\Z[G]$ is trivial: $(\Z[G])^\times=\{\pm 1,\pm a,\pm a^2\}$.
\item If $r\in N_d^d$ is a normalized exact relative tuple over $(G,a)$, then $J(r)\in\GL_d(\Z[G])$, its augmentation $E(r):=J(r)(1)=\widetilde{J}(\tilde{r})(1)$ lies in $\GL_d(\Z)$ with $\det E(r)\in\{\pm 1\}$, and there is a unique $h=h(r)\in\{0,1,2\}$ such that $\det J(r)=(\det E(r))\,a^h$ in $\Z[G]$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), every element of $G*F_d$ (respectively $\widetilde{G}*F_d$) has a unique reduced free-product normal form, which may be rewritten sequentially from left to right by commuting powers of $a$ (respectively $\tilde{a}$) to the far right to give a unique product $u a^\ell$ with $\ell\in\{0,1,2\}$ and $u$ reduced in $\{x_{j,\ell}^{\pm 1}\}$ (respectively $\tilde{u}\tilde{a}^m$ with $m\in\Z$ and $\tilde{u}$ reduced in $\{\tilde{x}_{j,m}^{\pm 1}\}$). Restricting to $\ell=0$ (respectively $m=0$) proves free generation of $N_d$ and $\widetilde{N}_d$. The homomorphism $q_d|_{\widetilde{N}_d}\colon\widetilde{N}_d\to N_d$ sends $\tilde{x}_{j,m}\mapsto x_{j,m\bmod 3}$; quotienting the free group $\widetilde{N}_d$ by $\ncl{\tilde{x}_{j,m+3}\tilde{x}_{j,m}^{-1} : 1\le j\le d,\ m\in\Z}_{\widetilde{N}_d}$ identifies $\tilde{x}_{j,m}$ with $\tilde{x}_{j,m\bmod 3}$ and maps isomorphically onto $N_d$ on $\{\tilde{x}_{j,0},\tilde{x}_{j,1},\tilde{x}_{j,2}\}_{j=1}^d$. Hence $\ker(q_d|_{\widetilde{N}_d})$ is normally generated in $\widetilde{N}_d$ by $\tilde{x}_{j,m+3}\tilde{x}_{j,m}^{-1}$, which translates on words in $\{\tilde{x}_{j,m}^{\pm 1}\}$ directly into free cancellations and single-letter shifts $m\leftrightarrow m\pm 3$.

For~(2), $\frac{\partial\tilde{x}_{k,m}}{\partial x_j}=\tilde{a}^m\delta_{jk}$ and $\frac{\partial\tilde{x}_{k,m}^{-1}}{\partial x_j}=-\tilde{x}_{k,m}^{-1}\tilde{a}^m\delta_{jk}$, whose images under $\widetilde{\rho}_d$ are $\pm t^m\delta_{jk}$. Because every prefix of $\tilde{r}_i$ lies in $\widetilde{N}_d=\ker(\widetilde{\rho}_d)$, the product rule gives~\eqref{eq:laurent-fox}. Modulo $t^3-1$, free cancellations and shifts $m\leftrightarrow m\pm 3$ leave $\widetilde{J}(\tilde{r})(t)\bmod(t^3-1)$ unchanged, so $J(r)$ depends only on $r$.

For~(3) (Higman~\cite{Higman1940}), let $u=c_0+c_1 a+c_2 a^2\in(\Z[G])^\times$ with $c_0,c_1,c_2\in\Z$. Applying the ring homomorphisms $\varepsilon\colon\Z[G]\to\Z$ ($a\mapsto 1$) and $\chi,\bar{\chi}\colon\Z[G]\to\Z[\omega]$ ($a\mapsto\omega,\omega^2$ where $\omega=e^{2\pi i/3}$) sends $u$ into $\Z^\times=\{\pm 1\}$ and $(\Z[\omega])^\times$. Since $|\alpha|^2\in\Z_{\ge 0}$ for every $\alpha\in\Z[\omega]$, invertibility in $\Z[\omega]$ forces $|\chi(u)|^2=|\bar{\chi}(u)|^2=1$. By Parseval's identity on $C_3$,
\[
  3(c_0^2+c_1^2+c_2^2) = |\varepsilon(u)|^2 + |\chi(u)|^2 + |\bar{\chi}(u)|^2 = 1 + 1 + 1 = 3,
\]
so $c_0^2+c_1^2+c_2^2=1$. Integrality forces one coefficient to be $\pm 1$ and the other two to be $0$.

For~(4), by~(1) the abelianization $N_d/[N_d,N_d]$ is the free left $\Z[G]$-module of rank $d$ with basis $[x_1],\dots,[x_d]$ (where $a^\ell\cdot[x_j]=[x_{j,\ell}]$), and by~(2) the class of $r_i\in N_d$ in $N_d/[N_d,N_d]$ is $\sum_{j=1}^d J_{ij}(r)[x_j]$. Because $\ncl{r_1,\dots,r_d}_{G*F_d}=N_d$ and conjugation by $a^\ell$ acts as $\Z[G]$-scalar multiplication by $a^\ell$ on $N_d/[N_d,N_d]$, the $d$ rows of $J(r)$ generate $\Z[G]^d$ as a $\Z[G]$-module. Thus the $\Z[G]$-endomorphism of $\Z[G]^d\cong\Z^{3d}$ defined by $J(r)$ is a surjective endomorphism of a free abelian group of finite rank $3d$, hence an isomorphism, so $J(r)\in\GL_d(\Z[G])$. Applying $\det$ and~(3) yields $\det J(r)=\varepsilon_0 a^h$ for unique $\varepsilon_0\in\{\pm 1\}$ and $h\in\{0,1,2\}$, and evaluating $\varepsilon\colon a\mapsto 1$ gives $\det E(r)=\varepsilon(\det J(r))=\varepsilon_0\in\{\pm 1\}$, so $E(r)\in\GL_d(\Z)$.
\end{proof}

\begin{lemma}\label{lem:seed-exact}
The word $k(a,x)=x[x_1,x_2]=x_0 x_1 x_2 x_1^{-1}x_2^{-1}\in N_1$ is conjugate and index-shifted from entry~\textup{T1} ($n=3$) of Cremona and Edjvet~\cite[Appendix~A]{CE2010}, coincides after generator renaming with the moving relator of Hog-Angeloni and Metzler~\cite[\S\textup{I}, second example]{HAM2006}, and is a normalized exact relative $1$-tuple over $(G,a)$ whose canonical lift $\tilde{k}=\tilde{x}_{0}\tilde{x}_{1}\tilde{x}_{2}\tilde{x}_{1}^{-1}\tilde{x}_{2}^{-1}\in\widetilde{N}_1$ satisfies $\widetilde{J}(\tilde{k})(t)=1$ and $J(k)=1$.
\end{lemma}

\begin{proof}
In $N_1=F(x_0,x_1,x_2)$, entry~\textup{T1} of~\cite[Appendix~A]{CE2010} is $t_1=x_0^{-1}x_1^{-1}x_2 x_0 x_1$; conjugating by $(x_0^{-1}x_1^{-1})^{-1}=x_1 x_0$ gives $x_2 x_0 x_1 x_0^{-1}x_1^{-1}$, and shifting indices by $i\mapsto i+1\pmod 3$ (conjugating by $a$ in $G*\langle x\rangle$) gives $x_0 x_1 x_2 x_1^{-1}x_2^{-1}=k(a,x)$. Similarly, renaming $(a,t)\mapsto(x,a)$ in $a[t^2(a),t(a)]^{-1}$ of~\cite[p.~335]{HAM2006} gives $x_0[x_2,x_1]^{-1}=x_0[x_1,x_2]=k(a,x)$.

To give a self-contained proof that $\ncl{k}_{G*\langle x\rangle}=N_1$, write $u=x_0$, $v=x_1$, $w=x_2$, with uppercase letters $U=u^{-1}$, $V=v^{-1}$, $W=w^{-1}$, so the three $G$-conjugates of $k$ in $N_1=F(u,v,w)$ are
\[
  R_1 = \word{uvwVW},\qquad
  R_2 = a R_1 a^{-1} = \word{vwuWU},\qquad
  R_3 = a^2 R_1 a^{-2} = \word{wuvUV},
\]
with inverses $R_1^{-1}=\word{wvWVU}$, $R_2^{-1}=\word{uwUWV}$, and $R_3^{-1}=\word{vuVUW}$. Starting from $W_0=R_1=\word{uvwVW}\in\ncl{R_1,R_2,R_3}_{F_3}$, each row $m\in\{1,\dots,8\}$ of Table~\ref{tab:eight-steps} rotates $W_{m-1}$ cyclically left by $i_m$ letters (conjugating by the inverse of its length-$i_m$ prefix), multiplies on the right by the left $j_m$-rotation of $R_{|b_m|}^{\sgn(b_m)}$, and freely and cyclically reduces (conjugating by the inverse of the cancelled outer prefix) to produce $W_m\in\ncl{R_1,R_2,R_3}_{F_3}$.

\begin{table}[ht]
\centering
\caption{Eight-step cyclic-rotation derivation of $\word{UVW}=(wvu)^{-1}$ from $R_1=\word{uvwVW}$, $R_2=\word{vwuWU}$, and $R_3=\word{wuvUV}$ in $F(u,v,w)$.}\label{tab:eight-steps}
{\footnotesize\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}rcclll@{}}
\toprule
$m$ & $(i_m,b_m,j_m)$ & Rot.\ $W_{m-1}$ & Rot.\ $R_{|b_m|}^{\sgn(b_m)}$ & Reduced product & $W_m$ \\
\midrule
$1$ & $(1,-3,3)$ & $\word{vwVWu}$ & $\word{UWvuV}$ & $\word{vwVWWvuV}$ & $\word{wVWWvu}$ \\
$2$ & $(0,+2,4)$ & $\word{wVWWvu}$ & $\word{UvwuW}$ & $\word{wVWWvvwuW}$ & $\word{VWWvvwu}$ \\
$3$ & $(0,+3,3)$ & $\word{VWWvvwu}$ & $\word{UVwuv}$ & $\word{VWWvvwVwuv}$ & $\word{WWvvwVwu}$ \\
$4$ & $(0,-2,2)$ & $\word{WWvvwVwu}$ & $\word{UWVuw}$ & $\word{WWvvwVVuw}$ & $\word{WvvwVVu}$ \\
$5$ & $(3,-1,3)$ & $\word{wVVuWvv}$ & $\word{VUwvW}$ & $\word{wVVuWvUwvW}$ & $\word{VuWvUw}$ \\
$6$ & $(0,-1,2)$ & $\word{VuWvUw}$ & $\word{WVUwv}$ & $\word{VuWvUVUwv}$ & $\word{uWvUVUw}$ \\
$7$ & $(0,-2,3)$ & $\word{uWvUVUw}$ & $\word{WVuwU}$ & $\word{uWvUVUVuwU}$ & $\word{vUVUVu}$ \\
$8$ & $(0,-3,3)$ & $\word{vUVUVu}$ & $\word{UWvuV}$ & $\word{vUVUVWvuV}$ & $\word{UVW}$ \\
\bottomrule
\end{tabular}}
\end{table}

In Step~$8$, peeling the three matching outer inverse pairs $\word{v}\cdots\word{V}$, $\word{U}\cdots\word{u}$, and $\word{V}\cdots\word{v}$ from $\word{vUVUVWvuV}$ yields $W_8=\word{UVW}=(wvu)^{-1}\in\ncl{R_1,R_2,R_3}_{F_3}$, hence $wvu\in\ncl{R_1,R_2,R_3}_{F_3}$ and its cyclic conjugate $vuw=w^{-1}(wvu)w\in\ncl{R_1,R_2,R_3}_{F_3}$. Let $N=\ncl{R_1,R_2,R_3}_{F_3}$. We then have in $F(u,v,w)$:
\begin{align*}
  A &:= W_8 R_3 = (\word{UVW})(\word{wuvUV}) = \word{UVuvUV} \in N,\\
  B &:= (uvw)(vuw)^{-1}(uvw)^{-1}\,R_1\,(wvu) = (\word{uvUVVW})(\word{wvu}) = \word{uvUVu} \in N,\\
  C &:= (U A u)\,B^{-1} = (\word{UUVuvUVu})(\word{UvuVU}) = \word{UUV} \in N,
\end{align*}
and therefore
\[
  C^{-1}\,(u C U)\,B = (\word{vuu})(\word{UVU})(\word{uvUVu}) = (\word{vuu})(\word{UUVu}) = u \in N.
\]
Conjugating by $a$ and $a^2$ yields $v,w\in N$, so $N=F(u,v,w)=N_1$. Finally, by~\eqref{eq:laurent-fox}, $\widetilde{J}(\tilde{k})(t)=1+t+t^2-t-t^2=1$, giving $J(k)=1$.
\end{proof}

\begin{proposition}\label{prop:iterated-simple}
Let $d\ge 1$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item If $r,s\in N_d^d$ are normalized exact relative tuples over $(G,a)$, then $r\circ s\in N_d^d$ is normalized exact with $J(r\circ s)=J(r)J(s)$ in $\GL_d(\Z[G])$, and $\sigma(r)\in N_d^d$ is normalized exact with $J(\sigma(r))=\sigma(J(r))$.
\item For every $n\in\Z$, $k_n\in N_1$ is normalized exact over $(G,a)$ with $J(k_n)=1\in\Z[G]$, and the inclusion $L\hookrightarrow K_n$ is a simple-homotopy equivalence.
\item More generally, for a normalized exact $d$-tuple $r$, attaching its $d$ edges and $d$ relator discs to $L$ gives a simple-homotopy equivalence from $L$ to the resulting complex.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), let $\psi_s\colon G*F_d\to G*F_d$ fix $G$ and send $x_j\mapsto s_j\in N_d=\ker(\rho_d)$. Then $\rho_d\circ\psi_s=\rho_d$, so $(r\circ s)_i=\psi_s(r_i)\in N_d$ and $\ncl{r\circ s}_{G*F_d}\subseteq N_d$. Because $r$ is exact, each generator $x_j$ ($1\le j\le d$) is a product of conjugates of $r_1^{\pm 1},\dots,r_d^{\pm 1}$ in $G*F_d$; applying the endomorphism $\psi_s$ expresses $s_j=\psi_s(x_j)$ as the corresponding product of conjugates of $\psi_s(r_1)^{\pm 1},\dots,\psi_s(r_d)^{\pm 1}$. Hence $s_1,\dots,s_d\in\ncl{r\circ s}_{G*F_d}$, so $N_d=\ncl{s}_{G*F_d}\subseteq\ncl{r\circ s}_{G*F_d}\subseteq N_d$. By the Fox chain rule on $G*F_d$,
\[
  \rho_d\!\left(\frac{\partial\psi_s(r_i)}{\partial x_k}\right)
  = \sum_{j=1}^d \rho_d\!\left(\psi_s\!\left(\frac{\partial r_i}{\partial x_j}\right)\right)\rho_d\!\left(\frac{\partial s_j}{\partial x_k}\right)
  = \sum_{j=1}^d J_{ij}(r)\,J_{jk}(s),
\]
since $\rho_d\circ\psi_s=\rho_d$. Thus $J(r\circ s)=J(r)J(s)$. Applying the automorphism $\sigma* \mathrm{id}_{F_d}$ of $G*F_d$ preserves $N_d$ and transforms $J(r)$ entrywise by $\sigma$.

For~(2), $k_0=x$ has $\ncl{x}_{G*\langle x\rangle}=N_1$ and $J(x)=1$. Lemma~\ref{lem:seed-exact} and induction via~(1) prove that $k_n$ ($n\ge 0$) is normalized exact with $J(k_n)=1$, and applying $\sigma$ extends both properties to $k_{-n}(a,x)=\sigma(k_n(a,x))$ for $n>0$.

On fundamental groups, exactness of $k_n$ implies that $L\hookrightarrow K_n$ induces the isomorphism $G\xrightarrow{\cong}(G*\langle x\rangle)/\ncl{k_n}=\pi_1(K_n,v_0)$. Let $\widetilde{K}_n$ be the universal cover of $K_n$, and let $\widetilde{L}\subset\widetilde{K}_n$ be the preimage of $L$, which is the universal cover of $L$. Choose basepointed lifts $\tilde{e}_x^1$ and $\tilde{e}^2$ of the two relative cells of $K_n\setminus L$. The relative cellular chain complex $C_*(\widetilde{K}_n,\widetilde{L})$ over $\Z[G]$ is concentrated in degrees $2$ and $1$,
\begin{equation}\label{eq:rel-chains}
  0 \longrightarrow C_2(\widetilde{K}_n,\widetilde{L}) \xrightarrow{\;\partial_2\;} C_1(\widetilde{K}_n,\widetilde{L}) \longrightarrow 0,
\end{equation}
consisting of free rank-$1$ left $\Z[G]$-modules with preferred cellular bases $[\tilde{e}^2]$ and $[\tilde{e}_x^1]$ on which $\partial_2$ acts by the $1\times 1$ matrix $J(k_n)=1\in\GL_1(\Z[G])$. Because $\partial_2$ is an isomorphism, $H_*(\widetilde{K}_n,\widetilde{L};\Z)=0$. Since $\pi_1(L)\xrightarrow{\cong}\pi_1(K_n)$ and $\widetilde{L},\widetilde{K}_n$ are simply connected CW complexes, Whitehead's theorem implies that $L\hookrightarrow K_n$ is a homotopy equivalence, and its Whitehead torsion~\cite[\S22]{Cohen1973} is represented by $\pm[J(k_n)]=\pm[1]=0\in\Wh(G)$. Thus $L\hookrightarrow K_n$ is a simple-homotopy equivalence.

For~(3), the same argument gives an isomorphism on fundamental groups and an invertible relative boundary matrix by Lemma~\ref{lem:kernel-fox}(4), using rows for attaching discs. To conclude simplicity for a matrix of arbitrary size we also need control of the kernel of the determinant. Here are the details. In $R=\Z[C_3]$ the ideals $I=(a-1)$ and $J=(1+a+a^2)$ have zero intersection, since multiples of $1+a+a^2$ have augmentation zero only if they vanish. The quotient rings by $I,J,I+J$ are respectively $\Z,\Z[\omega],\mathbb F_3$, where $\omega=e^{2\pi i/3}$. The Mayer--Vietoris sequence and the vanishing of $K_2$ of finite fields~\cite[Ch.~III, Theorem~5.8 and Corollary~6.1.1]{Weibel} give an injection
\[
 K_1(R)\ \longrightarrow\ K_1(\Z)\oplus K_1(\Z[\omega]).
\]
Both targets are detected by determinants, by elementary reduction over Euclidean rings (for the Eisenstein integers use the norm and the triangular lattice). Thus the determinant on $K_1(R)$ is injective. Lemma~\ref{lem:kernel-fox}(3) now gives $\Wh(C_3)=K_1(R)/\langle\pm a\rangle=0$, so the torsion vanishes. Part~(2) used only the identity boundary.
\end{proof}

\section{The circle-equivariant invariant and the seed calculation}\label{sec:invariant}

\subsection{Circle action, orientations, and good endpoints}\label{subsec:equivariant-setup}
Identify $S=\SU$ with the group of unit quaternions in $\HH=\R\oplus\R\qi\oplus\R\qj\oplus\R\qk$. Orient its Lie algebra $\mathfrak{su}(2)=T_1 S=\operatorname{Im}\HH$ by the ordered basis $(\qi,\qj,\qk)$, and orient $S$ by left translation $L_X\colon T_1 S\to T_X S$ (equivalently right translation $R_X$, since $\Ad(X)\in\SO(3)$ has determinant $+1$); in $\HH$ oriented by $(1,\qi,\qj,\qk)$, $(X,X\qi,X\qj,X\qk)$ is positively oriented at every $X\in S$. For $d\ge 1$, give $T=S^d$ the product orientation $(\qi_1,\qj_1,\qk_1,\dots,\qi_d,\qj_d,\qk_d)$ at $\one=(1,\dots,1)$.

Let $U=\R/2\pi\Z$ act diagonally on $T$ by simultaneous conjugation around the $\qi$-axis:
\begin{equation}\label{eq:circle-action}
  (\psi\cdot X)_r = e^{\qi\psi/2} X_r e^{-\qi\psi/2},\qquad e^{\qi\psi/2}=\cos\frac{\psi}{2}+\sin\frac{\psi}{2}\,\qi \quad (1\le r\le d),
\end{equation}
which is well-defined modulo $2\pi$ because $(-1)X_r(-1)^{-1}=X_r$, fixes $1$ and $\qi$, and rotates $\qj$ toward $+\qk$: $e^{\qi\psi/2}\qj e^{-\qi\psi/2}=\cos\psi\,\qj+\sin\psi\,\qk$. The fixed-point set is the maximal torus
\[
  T^U = (S_\qi^1)^d,\qquad S_\qi^1 = \{\cos\alpha+\sin\alpha\,\qi : \alpha\in\R/2\pi\Z\}.
\]
For any $X\in T\setminus T^U$, at least one component $X_r=c_r+p_r\qi+q_r\qj+s_r\qk$ has $(q_r,s_r)\neq(0,0)$, on which $\psi\in\R/2\pi\Z$ rotates $(q_r,s_r)$ through full angle $\psi$. Consequently, $U$ acts \emph{strictly freely} on $T\setminus T^U$, so $(T\setminus T^U)/U$ is a smooth $(3d-1)$-manifold. Let
\begin{equation}\label{eq:orbit-vector}
  \xi(X) = \left.\frac{\mathrm{d}}{\mathrm{d}\psi}\right|_{\psi=0}(\psi\cdot X) \in T_X T, \qquad
  \xi_r(c_r+p_r\qi+q_r\qj+s_r\qk) = -s_r\qj + q_r\qk,
\end{equation}
be the nowhere-vanishing orbit tangent vector on $T\setminus T^U$.

At $\one\in T$, identify $\R\qj_r\oplus\R\qk_r$ with $\C$ via $u\qj_r+v\qk_r\leftrightarrow u+iv$ ($u,v\in\R$), so the complex orientation $(1,i)$ matches $(\qj_r,\qk_r)$ and the $U$-action is scalar multiplication $z\mapsto e^{i\psi}z$. This decomposes $T_\one T=\R^d\oplus\C^d$ into the trivial real representation $\R^d=\bigoplus_{r=1}^d\R\qi_r$ and the standard complex representation $\C^d$. Moving each $\qi_r$ past the $(r-1)$ pairs $(\qj_1,\qk_1),\dots,(\qj_{r-1},\qk_{r-1})$ requires $\sum_{r=1}^d 2(r-1)=d(d-1)$ transpositions, an even number for every $d\ge 1$; hence \emph{the split orientation on $\R^d\oplus\C^d$ agrees with the product orientation on $T_\one T$ with sign $+1$}.

Given a normalized exact tuple $r\in N_d^d$ and a normalized lift $\tilde{r}=(\tilde{r}_1,\dots,\tilde{r}_d)\in\widetilde{N}_d^d$ written in $\{\tilde{x}_{j,m}^{\pm 1}\}$, set $A(\theta)=e^{\qi\theta/2}\in S_\qi^1$ ($\theta\in\R$) and define $f_\theta\colon T\to T$ by evaluating $\tilde{a}\mapsto A(\theta)$ and $x_j\mapsto X_j$, so $\tilde{x}_{j,m}$ evaluates to $A(\theta)^m X_j A(\theta)^{-m}=\bigl((m\theta)\cdot X\bigr)_j$.
\begin{itemize}
\item \emph{Equivariance and fixed-torus restriction.} Because $e^{\qi\psi/2}$ commutes with $A(\theta)$, $f_\theta(\psi\cdot X)=\psi\cdot f_\theta(X)$ for all $\psi\in U$ and $X\in T$. On the abelian torus $T^U=(S_\qi^1)^d$, all $A(\theta)$-conjugations act trivially, so $(f_\theta|_{T^U}(X))_i=\prod_{j=1}^d X_j^{E_{ij}(r)}$ (written $X^{E(r)}$) is independent of $\theta$ and $\tilde{r}$. Since $E(r)\in\GL_d(\Z)$ by Lemma~\ref{lem:kernel-fox}(4), $(f_\theta|_{T^U})^{-1}(\one)=\{\one\}$ for all $\theta\in\R$.
\item \emph{Differential at $\one$.} We have $f_\theta(\one)=\one$, and on $T_\one T=\R^d\oplus\C^d$,
\begin{equation}\label{eq:df-split}
  \mathrm{d}f_\theta(\one) = E(r)\oplus D(\theta),\qquad D(\theta) = \widetilde{J}(\tilde{r})(e^{i\theta})\in M_d(\C).
\end{equation}
\item \emph{Good angles.} Call $\theta_m=2\pi m/3$ ($m\in\Z$) a \emph{good angle}. At $\theta_m$, $A(\theta_m)^3=e^{\qi\pi m}=(-1)^m$; setting $A_m:=(-1)^m A(\theta_m)\in S$ gives $A_m^3=((-1)^m)^3(-1)^m=1$. Because replacing $A(\theta_m)$ by $-A(\theta_m)$ leaves every conjugate $A(\theta_m)^k X_j A(\theta_m)^{-k}$ unchanged, $f_{\theta_m}(X)$ coincides with the evaluation of $r\in N_d^d$ under the group homomorphism $\Phi_{m,X}\colon G*F_d\to S$ defined by $\Phi_{m,X}(a)=A_m$ and $\Phi_{m,X}(x_j)=X_j$. If $f_{\theta_m}(X)=\one$, then $\Phi_{m,X}$ kills $r_1,\dots,r_d$, hence kills $\ncl{r}_{G*F_d}=N_d\ni x_1,\dots,x_d$, forcing $X=\one$. Moreover, by Lemma~\ref{lem:kernel-fox}(4),
\begin{equation}\label{eq:good-det}
  \det_{\C} D(\theta_m) = \bigl(\det J(r)\bigr)(e^{2\pi i m/3}) = (\det E(r))\,e^{2\pi i h(r) m/3} \neq 0,
\end{equation}
so $\mathrm{d}f_{\theta_m}(\one)=E(r)\oplus D(\theta_m)$ is invertible.
\end{itemize}

\begin{definition}\label{def:admissible}
Let $I=[\theta_-,\theta_+]$ be a compact interval ($-\infty<\theta_-<\theta_+<\infty$) and let $E\in\GL_d(\Z)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item A smooth $U$-equivariant map $F\colon I\times T\to T$, $F(\theta,X)=F_\theta(X)$, is \emph{admissible} (with exponent matrix $E$) if $F_\theta|_{T^U}(X)=X^E$ for all $\theta\in I$ (whence $F_\theta(\one)=\one$ and $\mathrm{d}F_\theta(\one)=E\oplus D_F(\theta)$ on $\R^d\oplus\C^d$), and at both endpoints $\theta\in\{\theta_-,\theta_+\}$ one has $F_\theta^{-1}(\one)=\{\one\}$ and $D_F(\theta)\in\GL_d(\C)$.
\item An admissible path $F$ on $I$ is \emph{regular} if $D_F(\theta)\in\GL_d(\C)$ for all $\theta\in I$ and $\one\in T$ is a regular value of $F|_{I\times(T\setminus T^U)}$ (equivalently, at every zero $(\theta,X)\in F^{-1}(\one)\cap(I\times(T\setminus T^U))$, one has $\theta\in(\theta_-,\theta_+)$ and $\ker\mathrm{d}F_{(\theta,X)}=\R(0,\xi(X))$).
\item For a regular admissible path $F$ on $I$, $F^{-1}(\one)\cap(I\times(T\setminus T^U))$ consists of finitely many isolated free $U$-orbits $\mathcal{O}=\{\theta\}\times(U\cdot X)$ (Lemma~\ref{lem:perturbation}(1)). At a representative $X\in T\setminus T^U$ of $\mathcal{O}$, choose a $(3d-1)$-frame $H=(h_1,\dots,h_{3d-1})$ in $T_X T$ such that $(\xi(X),h_1,\dots,h_{3d-1})$ is positively oriented in $T_X T$, and define the signed orbit multiplicity
\begin{equation}\label{eq:orbit-sign}
  \varepsilon_F(\mathcal{O}) := (\det E)\,\sgn\det\bigl(\mathrm{d}F_{(\theta,X)}|_{(\partial_\theta,H)}\bigr) \in \{\pm 1\},
\end{equation}
using the ordered $3d$-frame $(\partial_\theta,h_1,\dots,h_{3d-1})$ and the orientation of $T_\one T$. By $U$-equivariance and $\Ad(e^{\qi\psi/2})^{\oplus d}\in\SO(T_\one T)$, $\varepsilon_F(\mathcal{O})$ is independent of $X\in\mathcal{O}$ and $H$. Define the \emph{signed orbit count}, \emph{normal-derivative winding}, and \emph{corrected interval count} by
\begin{equation}\label{eq:NW-def}
  N_F(I) = \sum_{\mathcal{O}}\varepsilon_F(\mathcal{O})\in\Z,\qquad
  w_F(I) = \frac{1}{2\pi}\int_{\theta_-}^{\theta_+}\frac{\mathrm{d}}{\mathrm{d}\theta}\arg\det_{\C} D_F(\theta)\,\mathrm{d}\theta\in\R,
\end{equation}
and $A_F(I):=N_F(I)+w_F(I)$.
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:integrality}
Let $r\in N_d^d$ be normalized exact over $(G,a)$ with $\det J(r)=(\det E(r))\,a^h$ ($h\in\{0,1,2\}$), and let $F$ be any regular admissible path on $I_m=[2\pi m/3,2\pi(m+1)/3]$ ($m\in\Z$) agreeing at $\partial I_m$ with the word-evaluation path $f_\theta$ of a normalized lift $\tilde{r}\in\widetilde{N}_d^d$. Then $w_F(I_m)\equiv h/3\pmod{\Z}$ and $A_F(I_m)\in\frac{h}{3}+\Z$. In particular, for any regular admissible perturbations $F_0$ on $I_0=[0,2\pi/3]$ and $F_1$ on $I_1=[2\pi/3,4\pi/3]$ agreeing with $f_\theta$ at $\{0,2\pi/3,4\pi/3\}$, the difference $A_{F_0}(I_0)-A_{F_1}(I_1)$ is an integer.
\end{lemma}

\begin{proof}
By~\eqref{eq:good-det}, at the endpoints of $I_m$ we have
\[
  \frac{\det_{\C} D_F(2\pi(m+1)/3)}{\det_{\C} D_F(2\pi m/3)}
  = \frac{(\det E(r))\,e^{2\pi i h(m+1)/3}}{(\det E(r))\,e^{2\pi i h m/3}}
  = e^{2\pi i h/3}.
\]
Thus the continuous argument change $2\pi w_F(I_m)$ differs from $2\pi h/3$ by an integer multiple of $2\pi$, so $w_F(I_m)\in\frac{h}{3}+\Z$. Since $N_F(I_m)\in\Z$, $A_F(I_m)\in\frac{h}{3}+\Z$ for every $m\in\Z$, and the fractional parts $h/3$ cancel in $A_{F_0}(I_0)-A_{F_1}(I_1)\in\Z$.
\end{proof}

\subsection{Equivariant perturbation, compactness, and the jump sign}\label{subsec:perturbation-jump}
Let $\exp\colon B_\delta(0)\subset\R^d\oplus\C^d\to V_\delta\subset T$ ($0<\delta<\pi$) be the $U$-equivariant product exponential chart around $\one$, with inverse $\log\colon V_\delta\to B_\delta(0)$, so $V_\delta\cap T^U=\exp((B_\delta(0)\cap(\R^d\times\{0\})))$.

\begin{lemma}\label{lem:perturbation}
Let $I=[\theta_-,\theta_+]$ and $E\in\GL_d(\Z)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every regular admissible path $F$ on $I$, $F^{-1}(\one)\cap(I\times(T\setminus T^U))$ is a compact subset of $(\theta_-,\theta_+)\times(T\setminus T^U)$ consisting of finitely many free $U$-orbits.
\item Every admissible path $F$ on $I$ admits arbitrarily $C^\infty$-small regular admissible perturbations $\widetilde{F}$ equal to $F$ on $(\partial I\times T)\cup(I\times T^U)$.
\item Let $H\colon[0,1]\times I\times T\to T$ be an \emph{admissible homotopy relative to $\partial I$} between regular admissible paths $F_0=H(0,\cdot,\cdot)$ and $F_1=H(1,\cdot,\cdot)$, meaning a smooth $U$-equivariant map such that $H(s,\theta,\cdot)|_{T^U}(X)=X^E$ for all $(s,\theta)\in[0,1]\times I$ and $H(s,\theta_\pm,X)$ is independent of $s\in[0,1]$ for both endpoints $\theta_\pm\in\partial I$. Then $H$ admits an arbitrarily $C^\infty$-small $U$-equivariant perturbation $\widetilde{H}$ agreeing with $H$ on $\bigl(\partial([0,1]\times I)\times T\bigr)\cup\bigl([0,1]\times I\times T^U\bigr)$ such that:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $D_{\widetilde{H}}\colon[0,1]\times I\to M_d(\C)$ misses $\{M\in M_d(\C) : \corank_{\C}(M)\ge 2\}$ and intersects $\Sigma_1=\{M\in M_d(\C) : \corank_{\C}(M)=1\}$ transversely at finitely many interior points $p_1,\dots,p_m\in(0,1)\times(\theta_-,\theta_+)$; and
\item $\one\in T$ is a regular value of $\widetilde{H}|_{[0,1]\times I\times(T\setminus T^U)}$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), apply the inverse function theorem to $(\theta,X)\mapsto(\theta,F_\theta(X))$ along $I\times\{\one\}$, where the derivative in $X$ is $E\oplus D_F(\theta)$. Near this compact locus all zeros lie on it. On $I\times (T^U\setminus\{\one\})$ there are no zeros because $E$ is unimodular. Thus the closure of the free zero set in the compact space $I\times T$ misses $I\times T^U$. It also misses $\partial I\times T$ by endpoint uniqueness. In particular we can choose a $U$-invariant neighborhood $W\subset T$ of $T^U$ and $\eta>0$ such that all free zeros lie in the interior of $K_0=[\theta_-+\eta,\theta_+-\eta]\times(T\setminus W)$, outside $I\times\overline W$. The free zero set is compact, and regularity makes its quotient a zero-dimensional manifold, hence a finite set. The compactness argument up to the last sentence uses only invertibility along the identity and the zero restrictions.

For~(2) and~(3), choose a smooth cutoff $\chi\colon[0,\infty)\to[0,1]$ equal to $1$ on $[0,\delta^2/16]$ and $0$ on $[\delta^2/4,\infty)$. For any smooth family $B(p)\in M_d(\C)$ ($p=\theta\in I$ or $p=(s,\theta)\in[0,1]\times I$) vanishing near the parameter boundary, replacing $F_p(\exp(y,z))$ on $V_\delta$ by
\[
  F_p^{\flat}(\exp(y,z)) := F_p(\exp(y,z))\cdot\exp\bigl(0,\ \chi(\|y\|^2+\|z\|^2)\,B(p)z\bigr)
\]
defines a smooth $U$-equivariant family equal to $F_p$ on $T^U$ (where $z=0$) and near the parameter boundary, with $\mathrm{d}F_p^{\flat}(\one)=E\oplus(D_F(p)+B(p))$. In $M_d(\C)$, the stratum $\Sigma_k=\{M : \corank_{\C}(M)=k\}$ is a smooth submanifold of complex codimension $k^2$, hence \emph{real codimension $2k^2$} ($2$ for $k=1$, and at least $8$ for $k\ge 2$). By relative Thom transversality, an arbitrarily small $B$ vanishing near the parameter boundary makes $D_{F^{\flat}}(\theta)\in\GL_d(\C)$ for all $\theta\in I$ in the $1$-parameter case ($1<2$), and satisfies~(3a) in the $2$-parameter case ($2<8$).

In~(2), apply this compactness argument to $F^\flat$. Over the free locus with $F^\flat$ in $V_\delta$, $\log F^\flat$ is a section of the associated bundle with fiber $\mathfrak{su}(2)^d$ on the orbit quotient. At a zero its derivative on a slice is the derivative of the map modulo the orbit direction. Choose finitely many relatively compact bundle charts covering the compact set of zero orbits, with closures in the interior of $K_0/U$ and in this logarithm domain. In each chart multiply the frame sections by smooth bumps positive on smaller sets still covering the zeros. Add to $\log F^\flat$ a small linear combination of these sections and exponentiate, leaving the map unchanged elsewhere. The parameter derivatives span the fiber near every old zero, and compactness excludes new zeros off this neighborhood for sufficiently small coefficients. Parametric transversality on the quotient therefore gives regularity. The supports avoid both the torus and the parameter boundary.

In~(3), the local calculation in the proof of Proposition~\ref{prop:jump-invariance} below, through the construction of $\gamma$, uses only~(3a). It gives transversality of all free zeros sufficiently close to each $(p_\nu,\one)$, even before imposing~(3b). Outside these neighborhoods, accumulation on the torus is excluded by the same inverse function and compactness argument as in~(1). At the parameter boundary, regularity on the two prescribed paths gives transversality also in a neighborhood of their free zeros. The other two edges have none. Thus the remaining nontransverse zero orbits lie in a compact part of the free interior. Use the same finite-frame perturbations there, keeping smaller protected neighborhoods unchanged. On the compact transition regions where the section was already transverse, transversality persists under sufficiently small $C^1$ changes. This proves~(3b) without altering~(3a).
\end{proof}

\begin{proposition}\label{prop:jump-invariance}
Under a homotopy $H\colon[0,1]\times I\times T\to T$ satisfying the hypotheses of Lemma~\ref{lem:perturbation}(3) between regular admissible paths $F_0$ and $F_1$, one has
\begin{equation}\label{eq:A-preserved}
  A_{F_1}(I) = A_{F_0}(I),\qquad\text{that is,}\qquad N_{F_1}(I) + w_{F_1}(I) = N_{F_0}(I) + w_{F_0}(I).
\end{equation}
In particular, for any admissible path $F$ on $I$, setting $A_F(I):=A_{\widetilde{F}}(I)$ for a regular admissible perturbation $\widetilde{F}$ as in Lemma~\ref{lem:perturbation}(2) is independent of the choice of $\widetilde{F}$ and invariant under admissible homotopies.
\end{proposition}

\begin{proof}
Replace $H$ by a perturbation satisfying~(3a) and~(3b) of Lemma~\ref{lem:perturbation} with $F_0$ and $F_1$ fixed. Orient the parameter rectangle $P=[0,1]\times I$ by $p=(s,\theta)$ in that order, so $\partial P$ is traversed counterclockwise: bottom $[0,1]\times\{\theta_-\}$ ($s$ increasing), right $\{1\}\times I$ ($\theta$ increasing), top $[0,1]\times\{\theta_+\}$ ($s$ decreasing), and left $\{0\}\times I$ ($\theta$ decreasing).

Fix an interior corank-one point $p_\nu=(s_\nu,\theta_\nu)\in(0,1)\times(\theta_-,\theta_+)$ of $D=D_H$. Choose $\C$-linear transformations $U_1,U_2\in\GL_d(\C)$ identifying $\C^d=V_0\oplus K_0$ on the domain and $\C^d=W_0\oplus C_0$ on the target, where $K_0=\ker D(p_\nu)\cong\C$, $V_0=K_0^\perp\cong\C^{d-1}$, $W_0=\operatorname{im} D(p_\nu)\cong\C^{d-1}$, $C_0=W_0^\perp\cong\C$, $U_2^{-1}D(p_\nu)U_1=I_{d-1}\oplus 0$, and $\det_{\C} U_1=\det_{\C} U_2$ (achieved by scaling the basis vector of $C_0$ in $\GL_1(\C)$). Every $\C$-linear isomorphism commutes with the $U$-action $e^{i\psi}$ and has positive real determinant $|\det_{\C} U_j|^2>0$, so both domain and target orientations on $\R^d\oplus\C^d=\R^d\oplus\C^{d-1}\oplus\C$ are preserved. In block form on $V_0\oplus K_0\to W_0\oplus C_0$,
\[
  \widetilde{D}(p) := U_2^{-1} D(p) U_1 = \begin{pmatrix} D_{11}(p) & D_{12}(p) \\ D_{21}(p) & D_{22}(p) \end{pmatrix},
  \qquad D_{11}(p_\nu)=I_{d-1},
\]
with $D_{12}(p_\nu)=0$, $D_{21}(p_\nu)=0$, and $D_{22}(p_\nu)=0$. For $p$ near $p_\nu$, $D_{11}(p)$ is invertible and the Schur complement
\begin{equation}\label{eq:schur}
  \alpha(p) := D_{22}(p) - D_{21}(p)\,D_{11}(p)^{-1} D_{12}(p) \in \C
\end{equation}
satisfies $\det_{\C} D(p)=\det_{\C}\widetilde{D}(p)=\det_{\C}(D_{11}(p))\,\alpha(p)$ with $\det_{\C} D_{11}(p_\nu)=1$. Transversality of $D$ to $\Sigma_1$ at $p_\nu$ means precisely that $\mathrm{d}_p\alpha(p_\nu)\colon\R^2\to\C\cong\R^2$ is a real linear isomorphism; put
\[
  \epsilon_\nu := \sgn\det_{\R}\bigl(\mathrm{d}_{(s,\theta)}\alpha(p_\nu)\bigr) \in \{\pm 1\},
\]
which equals the local winding index of $\det_{\C} D(p)$ around $p_\nu$.

In the exponential chart $(B,z)\in(\R^d\oplus\C^{d-1})\oplus\C$ near $0$, where $B=(y,w)$ has real dimension $b:=d+2(d-1)=3d-2$ and $z=u+iv$, write $\log H(p,\exp(B,z))=(F_B(p,B,z),F_Z(p,B,z))\in(\R^d\oplus\C^{d-1})\oplus\C$. Because $H(p,\one)=\one$, we have $F_B(p,0,0)=0$ and $F_Z(p,0,0)=0$ for all $p$, while $\frac{\partial F_B}{\partial B}(p_\nu,0,0)=E\oplus I_{\C^{d-1}}$ is invertible with real determinant $\det E$. By the implicit function theorem, near $(p_\nu,0,0)$ the equation $F_B(p,B,z)=0$ has a unique smooth solution $B=\Phi(p,z)$, which by uniqueness satisfies $\Phi(p,0)=0$, $\frac{\partial\Phi}{\partial p}(p,0)=0$, $\frac{\partial\Phi}{\partial z}(p_\nu,0)=(0,-D_{11}(p_\nu)^{-1}D_{12}(p_\nu))=0$, and $U$-equivariance $\Phi(p,e^{i\psi}z)=(y(p,z),e^{i\psi}w(p,z))$. Setting
\[
  h(p,z) := F_Z(p,\Phi(p,z),z) \in \C
\]
defines a smooth function satisfying $h(p,e^{i\psi}z)=e^{i\psi}h(p,z)$, $h(p,0)=0$, and complex linearization $\frac{\partial h}{\partial z}(p,0)=\alpha(p)$, $\frac{\partial h}{\partial\bar{z}}(p,0)=0$.

On the free quotient $z\neq 0$, each $U$-orbit meets the slice $\{z=r : r>0\}$ ($u=r>0$, $v=0$) in a unique point. Since $h(p,-r)=-h(p,r)$ (taking $\psi=\pi$), the integral form of Taylor's theorem $h(p,r)=r\int_0^1\partial_r h(p,tr)\,\mathrm{d}t$ shows that
\begin{equation}\label{eq:taylor-g}
  g(p,r) := \begin{cases} h(p,r)/r, & r\neq 0, \\ \alpha(p), & r=0 \end{cases}
\end{equation}
is $C^\infty$ for $(p,r)$ near $(p_\nu,0)$ and even in $r$, with $g(p_\nu,0)=\alpha(p_\nu)=0$, $\partial_r g(p_\nu,0)=0$, and $\mathrm{d}_p g(p_\nu,0)=\mathrm{d}_p\alpha(p_\nu)$ invertible. By the implicit function theorem, $g(p,r)=0$ defines a unique smooth curve $p=\gamma(r)$ for $|r|<\delta_1$ with $\gamma(0)=p_\nu$ and $\gamma'(0)=0$. Restricting to $r\in[0,\delta_1)$ shows that near $(p_\nu,\one)$ the quotient free-orbit zero manifold $\mathcal{Z}=\bigl(H^{-1}(\one)\cap(P\times(T\setminus T^U))\bigr)/U$ is a smooth half-open arc $[0,\delta_1)\ni r\mapsto(\gamma(r),[X(r)])$, where $X(r)=\exp(\Phi(\gamma(r),r),r+0i)$ is already transverse for $0<r<\delta_1$ and adjoins a single boundary endpoint $e_\nu=(p_\nu,\one)$ at $r=0$ (without any hypothesis on higher-order Taylor terms of $h$).

Adjoining $e_1,\dots,e_m$ compactifies $\mathcal{Z}$ to a compact smooth $1$-manifold with boundary $\overline{\mathcal{Z}}$ whose boundary points lie in $\{0,1\}\times(\theta_-,\theta_+)\times((T\setminus T^U)/U)$ or in $\{e_1,\dots,e_m\}$. Orient $\mathcal{Z}$ at any point $(s,\theta,[X])$ by requiring a tangent vector $\tau$ lifted to the local slice transverse to $\xi(X)$ to be positive whenever, for a $(3d-1)$-frame $H_X$ with $(\xi(X),H_X)$ positive in $T_X T$ and complementary slice vectors $W_1,\dots,W_{3d}\in\operatorname{span}(\partial_s,\partial_\theta,H_X)$, the domain sign of $(\tau,W_1,\dots,W_{3d})$ relative to $(\partial_s,\partial_\theta,H_X)$ equals $(\det E)\sgn\det\mathrm{d}H|_{(W_1,\dots,W_{3d})}$. At $s=1$ (outward normal $+\partial_s$, taking $(W_1,\dots,W_{3d})=(\partial_\theta,H_X)$) each zero orbit has oriented boundary sign $+\varepsilon_{F_1}(\mathcal{O})$; at $s=0$ (outward normal $-\partial_s$) each zero orbit has oriented boundary sign $-\varepsilon_{F_0}(\mathcal{O})$.

To determine the boundary sign at $e_\nu$ ($r=0$), pass to the eliminated coordinate $\widetilde{B}=B-\Phi(p,z)$ (a diffeomorphism near $(p_\nu,0,0)$ with identity Jacobian at $(p_\nu,0,0)$ since $\mathrm{d}\Phi(p_\nu,0)=0$). In coordinates $(s,\theta,\widetilde{B},u,v)$ along $(\gamma(r),0,r,0)$ for small $r>0$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $(\widetilde{B},u,v)$ is positively oriented in $T_\one T$, and $\frac{1}{r}\xi(X(r))\to+\partial_v$ as $r\to 0^+$. Moving $\partial_v$ past the $b+1$ coordinates $(\widetilde{B},u)$ has sign $(-1)^{b+1}$, so orienting $H_X$ in the slice spanned by $(\partial_{\widetilde{B}},\partial_u)$ with orbit first gives $(\partial_s,\partial_\theta,H_X)$ sign $(-1)^{b+1}$ relative to $(\partial_s,\partial_\theta,\partial_{\widetilde{B}},\partial_u)$.
\item Because $\gamma'(0)=0$, the inward curve tangent $\left.\frac{\mathrm{d}}{\mathrm{d}r}\right|_{r=0}(\gamma(r),0,r,0)$ is $+\partial_u=+\partial_r$. Taking $(W_1,\dots,W_{3d})=(\partial_s,\partial_\theta,\partial_{\widetilde{B}})$, moving $\partial_u$ to the front past the $b+2$ vectors $(\partial_s,\partial_\theta,\partial_{\widetilde{B}})$ contributes $(-1)^{b+2}$. The total domain factor is therefore $(-1)^{b+1}(-1)^{b+2}=(-1)^{2b+3}=-1$ for every rank $d\ge 1$.
\item Because $F_B(p,\Phi(p,z),z)\equiv 0$ holds identically on $\widetilde{B}=0$, the parameter derivative of the first block with $\widetilde B,z$ held fixed vanishes there. Reordering the target coordinates from $(\widetilde{B},u,v)$ to $(u,v,\widetilde{B})$ moves $2$ coordinates past $b$ coordinates (sign $(-1)^{2b}=+1$), making $\mathrm{d}H|_{(\partial_s,\partial_\theta,\partial_{\widetilde{B}})}$ block upper-triangular with diagonal blocks $\mathrm{d}_{(s,\theta)}h(\gamma(r),r)=r\,\mathrm{d}_{(s,\theta)}\alpha(p_\nu)+O(r^2)$ and $E\oplus I_{\C^{d-1}}+O(r)$. Its determinant is $r^2(\det E)\det_{\R}\mathrm{d}_{(s,\theta)}\alpha(p_\nu)+O(r^3)$, so multiplying by $\det E$ gives sign $+\epsilon_\nu$ for small $r>0$.
\end{enumerate}
Combining~(ii) and~(iii), the positive tangent of $\overline{\mathcal{Z}}$ at $r=0$ is $-\epsilon_\nu\partial_r$. Because $-\partial_r$ is the \emph{outward} tangent of $[0,\delta_1)$ at $r=0$, the oriented boundary coefficient at $e_\nu$ is $+\epsilon_\nu$. Since the signed sum of boundary points of the compact oriented $1$-manifold $\overline{\mathcal{Z}}$ vanishes,
\begin{equation}\label{eq:cobordism-sum}
  N_{F_1}(I) - N_{F_0}(I) + \sum_{\nu=1}^m \epsilon_\nu = 0.
\end{equation}

Meanwhile, on $P\setminus\{p_1,\dots,p_m\}$, the degree formula for a smooth map to $\C$ (or Stokes' theorem for $\mathrm{d}\arg/(2\pi)$ outside small discs) equates the counterclockwise winding of $\det_{\C} D(s,\theta)$ around $\partial P$ to $\sum_{\nu=1}^m\epsilon_\nu$. Because $H$ is relative to $\partial I$, $D(s,\theta_-)$ and $D(s,\theta_+)$ are constant in $s\in[0,1]$, so the horizontal edges $[0,1]\times\{\theta_-\}$ and $[0,1]\times\{\theta_+\}$ contribute zero winding. Consequently $w_{F_1}(I)-w_{F_0}(I)=\sum_{\nu=1}^m\epsilon_\nu$, which adds to~\eqref{eq:cobordism-sum} to prove~\eqref{eq:A-preserved}. Finally, sufficiently close equivariant maps $F,F'$ agreeing on the prescribed sets are joined by $F\exp(t\log(F^{-1}F'))$ for $0\le t\le1$, using pointwise group operations. This homotopy keeps those sets fixed. Concatenate such paths with the given admissible homotopy and smooth the joins by reparametrization. The regular-endpoint result proves independence of the perturbations and the general homotopy assertion.

As a local sign check take $d=1$, $E=(1)$ and the germ $(y,(s+i\tau+|z|^2)z)$ with $\tau=\theta-\theta_0$. The index of $\alpha=s+i\tau$ is $+1$. The orbit at $s<0$, $\tau=0$, $z=r=\sqrt{-s}$ has $\xi=r\partial_v$, $H=(\partial_y,\partial_u)$ and slice determinant $2r^3>0$. It disappears for $s>0$. The winding around the \emph{whole} parameter rectangle is $+1$. For example, on $[-h,h]\times[-T,T]$ the two vertical sides alone contribute $2\arctan(T/h)/\pi$ turns. In the global formula, fixed end maps make the \emph{horizontal} terms zero.
\end{proof}

\begin{remark}
If\label{rem:homotopy-rel-ends} $H$ still preserves the prescribed torus map and satisfies $H(s,\theta_\pm,\cdot)^{-1}(\one)=\{\one\}$ and $D_H(s,\theta_\pm)\in\GL_d(\C)$ without being constant in $s$ on $\partial I$, the same argument gives $A_{F_1}(I)-A_{F_0}(I)=w_{\mathrm{top}}-w_{\mathrm{bot}}$, where $w_{\mathrm{bot}}$ and $w_{\mathrm{top}}$ are the windings of $\det_{\C} D_H(s,\theta_\pm)$ along $s\in[0,1]$. The homotopies used to compare corrected counts below fix the two end maps.
\end{remark}

\subsection{Independence of lifts, move invariance, and additivity}\label{subsec:moves-additivity}
For a normalized exact tuple $r\in N_d^d$ and a normalized lift $\tilde{r}\in\widetilde{N}_d^d$, write $A_{\tilde{r}}(I_m):=A_{f}(I_m)$ on $I_m=[2\pi m/3,2\pi(m+1)/3]$ ($m\in\Z$) where $f$ is the word-evaluation path of $\tilde{r}$, and set
\begin{equation}\label{eq:Delta-def}
  \Delta(r,\tilde{r}) := A_{\tilde{r}}(I_0) - A_{\tilde{r}}(I_1) \in \Z, \qquad I_0=[0,2\pi/3],\quad I_1=[2\pi/3,4\pi/3].
\end{equation}

\begin{lemma}\label{lem:lift-move}
Let $d\ge 1$ and let $r\in N_d^d$ be normalized exact over $(G,a)$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\Delta(r,\tilde{r})$ is independent of the normalized lift $\tilde{r}\in\widetilde{N}_d^d$; we denote this common integer by $\Delta(r)$ (with $\Delta(\varnothing):=0$).
\item If $r'\in N_d^d$ is obtained from $r$ by a finite sequence of elementary Andrews--Curtis moves in $G*F_d$, then $r'$ is normalized exact and $\Delta(r')=\Delta(r)$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), by Lemma~\ref{lem:kernel-fox}(1) it suffices to examine a free cancellation/insertion and a single-occurrence index shift $\tilde{x}_{j,m}^\varepsilon\leadsto\tilde{x}_{j,m+3}^\varepsilon$. Free cancellation leaves the evaluation map $f_\theta\colon T\to T$ literally unchanged for every $\theta\in\R$. For a single shift $\tilde{x}_{j,m}^\varepsilon\leadsto\tilde{x}_{j,m+3}^\varepsilon$ in one entry $\tilde{r}_{i_0}$, introduce an independent real parameter $\phi\in\R$ and evaluate that distinguished occurrence as $A(\phi)A(\theta)^m X_j^\varepsilon A(\theta)^{-m}A(\phi)^{-1}$, keeping $A(\theta)$ at all other letters. This defines a smooth $U$-equivariant two-parameter family $F(\theta,\phi)\colon T\to T$ satisfying:
\begin{itemize}
\item $F(\theta,0)=f_\theta$ (from $\tilde{r}$), $F(\theta,3\theta)=f'_\theta$ (from the shifted lift $\tilde{r}'$), and $F(\theta,\phi+2\pi)=F(\theta,\phi)$ for all $(\theta,\phi)\in\R^2$ (since $A(\phi+2\pi)=-A(\phi)$);
\item $F(\theta,\phi)|_{T^U}(X)=X^{E(r)}$ for all $(\theta,\phi)\in\R^2$; and
\item at every lattice corner $(\theta_k,2\pi\ell)$ ($\theta_k=2\pi k/3$, $k,\ell\in\Z$), $F(\theta_k,2\pi\ell)=f_{\theta_k}$ has unique regular zero $\one$.
\end{itemize}
Note first that concatenation of two admissible paths $\alpha_1$ on $[a,b]$ and $\alpha_2$ on $[b,c]$ sharing a good endpoint at $b$ (smoothed by reparametrizing to be constant on small collars of $b$, an admissible homotopy relative to endpoints that creates neither free zeros nor winding on the collars) satisfies $A_{\alpha_1*\alpha_2}([a,c])=A_{\alpha_1}([a,b])+A_{\alpha_2}([b,c])$. For each $k\in\Z$, the vertical path $\gamma_k\colon[0,2\pi]\ni\phi\mapsto F(\theta_k,\phi)$ is an admissible loop with identical endpoints $f_{\theta_k}$, so $q_k:=A_{\gamma_k}([0,2\pi])\in\Z$. Over the rectangle $R_k=[\theta_k,\theta_{k+1}]\times[0,2\pi]$, the bottom edge ($\phi=0$) and top edge ($\phi=2\pi$) are the exact same path $\sigma_k=f|_{I_k}$. Because $R_k$ is contractible, $\gamma_k*\sigma_k$ (left edge then top edge) is homotopic inside $R_k$ relative to the corners $\{(\theta_k,0),(\theta_{k+1},2\pi)\}$ both to $\sigma_k*\gamma_{k+1}$ (bottom edge then right edge) and to the diagonal $[0,1]\ni\tau\mapsto F(\theta_k+\frac{2\pi}{3}\tau,2\pi\tau)$, which by $2\pi$-periodicity in $\phi$ equals $f'|_{I_k}\colon\theta\mapsto F(\theta,3\theta)$ on $I_k=[\theta_k,\theta_{k+1}]$. Proposition~\ref{prop:jump-invariance} and Remark~\ref{rem:homotopy-rel-ends} therefore give
\[
  q_k + A_{\tilde{r}}(I_k) = A_{\tilde{r}}(I_k) + q_{k+1} = A_{\tilde{r}'}(I_k) \qquad (\forall k\in\Z),
\]
forcing $q_k=q_{k+1}=:q\in\Z$ and $A_{\tilde{r}'}(I_k)=A_{\tilde{r}}(I_k)+q$ for all $k\in\Z$. Subtracting $k=0$ and $k=1$ cancels $q$, proving $\Delta(r,\tilde{r}')=\Delta(r,\tilde{r})$.

For~(2), since $N_d=\ker(\rho_d)$ is normal in $G*F_d$, every elementary Andrews--Curtis move in $G*F_d$ preserves both membership in $N_d^d$ and the normal closure $\ncl{r}_{G*F_d}=N_d$. Fix a single elementary move $r\mapsto r'$, choose a normalized lift $\tilde{r}\in\widetilde{N}_d^d$ of $r$, and choose a regular admissible perturbation $F_\theta$ of the evaluation path $f_\theta$ of $\tilde{r}$ on $I_k$ ($k\in\{0,1\}$) fixing $\partial I_k\times T$ and $I_k\times T^U$.
\begin{itemize}
\item \emph{Inversion of slot $i$ ($r'_i=r_i^{-1}$).} Lift $r'_i$ to $\tilde{r}_i^{-1}$ and define $F'_\theta(X)=\Psi(F_\theta(X))$, where $\Psi(Y_1,\dots,Y_d)=(Y_1,\dots,Y_i^{-1},\dots,Y_d)$. Applying $\Psi$ to the homotopy from $f_\theta$ to $F_\theta$ gives an admissible homotopy relative to $\partial I_k$ from $f'_\theta$ to $F'_\theta$, with $E(r')$ having row $i$ negated ($\det E(r')=-\det E(r)$). We have $(F'_\theta)^{-1}(\one)=F_\theta^{-1}(\one)$, and at every zero $(\theta,X)$, $\mathrm{d}F'_{(\theta,X)}=\mathrm{d}\Psi_\one\circ\mathrm{d}F_{(\theta,X)}$. Since $Y_i\mapsto Y_i^{-1}$ negates $\mathfrak{su}(2)_i$, $\det_{\R}\mathrm{d}\Psi_\one=(-1)^3=-1$, which cancels $\det E(r')=-\det E(r)$ in~\eqref{eq:orbit-sign}, giving $N_{F'}(I_k)=N_F(I_k)$. At $X=\one$, $D_{F'}(\theta)$ has row $i$ negated, so $\det_{\C} D_{F'}(\theta)=-\det_{\C} D_F(\theta)$ and $w_{F'}(I_k)=w_F(I_k)$.
\item \emph{Right multiplication ($r'_i=r_i r_j$, $j\neq i$).} Lift $r'_i$ to $\tilde{r}_i\tilde{r}_j$ and set $F'_\theta(X)=\Psi(F_\theta(X))$ with $\Psi(Y_1,\dots,Y_d)=(Y_1,\dots,Y_i Y_j,\dots,Y_d)$. Again $(F'_\theta)^{-1}(\one)=F_\theta^{-1}(\one)$, $\det E(r')=\det E(r)$, $\mathrm{d}\Psi_\one$ is block unitriangular of determinant $+1$ ($N_{F'}(I_k)=N_F(I_k)$), and $\det_{\C} D_{F'}(\theta)=\det_{\C} D_F(\theta)$ ($w_{F'}(I_k)=w_F(I_k)$).
\item \emph{Conjugation ($r'_i=g r_i g^{-1}$, $g\in G*F_d$).} Write $g=u a^M$ with $u\in N_d$ and $M\in\{0,1,2\}$, choose a normalized lift $\tilde{u}\in\widetilde{N}_d$ of $u$, and lift $r'_i$ to $\tilde{u}(\tilde{a}^M\tilde{r}_i\tilde{a}^{-M})\tilde{u}^{-1}\in\widetilde{N}_d$. Let $u_\theta(X)$ be the evaluation of $\tilde{u}$ at $(A(\theta),X)$, put $w_\theta(X):=u_\theta(X)A(\theta)^M\in S$, and define $F'_\theta(X)=\Psi_{\theta,X}(F_\theta(X))$ where $\Psi_{\theta,X}$ conjugates slot $i$ by $w_\theta(X)$. Because $u_\theta(\psi\cdot X)=e^{\qi\psi/2}u_\theta(X)e^{-\qi\psi/2}$ and $e^{\qi\psi/2}$ commutes with $A(\theta)^M$, $F'_\theta$ is $U$-equivariant; on the abelian torus $T^U$, $w_\theta(X)\in S_\qi^1$ commutes with $Y_i\in S_\qi^1$, so $F'_\theta|_{T^U}(X)=X^{E(r)}$ with $E(r')=E(r)$. Because $\Psi_{\theta,X}(\one)=\one$ identically in $(\theta,X)$, differentiating $F'(\theta,X)=\Psi_{\theta,X}(F(\theta,X))$ at any zero $(\theta,X)\in F^{-1}(\one)=(F')^{-1}(\one)$ eliminates the $(\theta,X)$-derivatives of $\Psi$ and yields
\[
  \mathrm{d}F'_{(\theta,X)} = \bigl(\mathrm{d}_Y\Psi_{\theta,X}(\one)\bigr)\circ\mathrm{d}F_{(\theta,X)}.
\]
On slot $i$, $\mathrm{d}_Y\Psi_{\theta,X}(\one)=\Ad(w_\theta(X))\in\SO(3)$ has real determinant $+1$, so $N_{F'}(I_k)=N_F(I_k)$. At $X=\one$, $\tilde{u}\in\widetilde{N}_d$ gives $u_\theta(\one)=1$ and $w_\theta(\one)=A(\theta)^M$, which acts on $\C_i\subset\C^d$ by scalar multiplication by $e^{i M\theta}$. Thus $\det_{\C} D_{F'}(\theta)=e^{i M\theta}\det_{\C} D_F(\theta)$, giving $w_{F'}(I_k)=w_F(I_k)+M/3$ on both $I_0$ and $I_1$.
\end{itemize}
In all three cases, $A_{F'}(I_0)-A_{F'}(I_1)=A_F(I_0)-A_F(I_1)$, proving $\Delta(r')=\Delta(r)$.
\end{proof}

Before proving additivity under substitution, we record the standard fixed-donor replacement macro in an arbitrary group.

\begin{lemma}\label{lem:fixed-donor}
Let $\Gamma$ be a group, let $(u_1,\dots,u_m)\in\Gamma^m$ ($m\ge 2$), fix $i\in\{1,\dots,m\}$, and let $K_i=\ncl{u_j : j\neq i}_\Gamma$. For every $u'_i\in u_i K_i$ (equivalently $K_i u_i$), $(u_1,\dots,u_i,\dots,u_m)\AC(u_1,\dots,u'_i,\dots,u_m)$ in $\Gamma^m$ by elementary moves modifying only slot~$i$ and leaving all $u_j$ ($j\neq i$) unchanged.
\end{lemma}

\begin{proof}
Since $k u_i=u_i(u_i^{-1}k u_i)$, it suffices to right-multiply slot~$i$ by a single conjugate $h u_j^\varepsilon h^{-1}$ ($j\neq i$, $h\in\Gamma$, $\varepsilon\in\{\pm 1\}$). For $\varepsilon=+1$, conjugate slot~$i$ by $h^{-1}$, right-multiply slot~$i$ by slot~$j$ to get $h^{-1}u_i h u_j$, and conjugate slot~$i$ by $h$ to get $u_i(h u_j h^{-1})$. For $\varepsilon=-1$, invert slot~$i$ to $u_i^{-1}$, apply the $\varepsilon=+1$ step with conjugator $u_i h$ to get $u_i^{-1}(u_i h)u_j(u_i h)^{-1}=h u_j h^{-1}u_i^{-1}$, and invert slot~$i$ back to $u_i(h u_j^{-1}h^{-1})$.
\end{proof}

\begin{proposition}\label{prop:additivity-sub}
The invariant $\Delta$ satisfies:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $\Delta(r\oplus s)=\Delta(r)+\Delta(s)$ for all normalized exact tuples $r\in N_{d_1}^{d_1}$ and $s\in N_{d_2}^{d_2}$;
\item every finite balanced presentation $Q=(q_1,\dots,q_m)\in F(z_1,\dots,z_m)^m$ of the trivial group on fresh letters is normalized exact over $(G,a)$ and satisfies $\Delta(Q)=0$ (in particular $\Delta(r,t_1,\dots,t_s)=\Delta(r)$ under singleton stabilization);
\item $\Delta(r\circ s)=\Delta(r)+\Delta(s)$ for all normalized exact tuples $r,s\in N_d^d$ ($d\ge 1$); and
\item $\Delta(\sigma(r))=-\Delta(r)$ for every normalized exact tuple $r\in N_d^d$, where $\sigma(a)=a^{-1}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), if $d_1=0$ or $d_2=0$ the identity is immediate. Both factors normally generate their own moving letters, so their union normally generates all moving letters and lies in the joint kernel. Assume $d_1,d_2\ge 1$, fix $I\in\{I_0,I_1\}$, and choose regular admissible perturbations $F^{(1)}$ on $T_1=S^{d_1}$ and $F^{(2)}$ on $T_2=S^{d_2}$ for normalized lifts of $r$ and $s$. Because $F^{(1)}$ and $F^{(2)}$ each have only finitely many free-zero angles in $\operatorname{int}(I)$, precomposing $F^{(2)}$ with an orientation-preserving diffeomorphism $\tau\colon I\to I$ equal to $\mathrm{id}$ near $\partial I$ (an admissible homotopy relative to $\partial I$, preserving $A_{F^{(2)}}(I)$) makes their sets of free-zero angles disjoint. Then $F_\theta(X_1,X_2)=(F_\theta^{(1)}(X_1),F_\theta^{(2)}(X_2))$ on $T_1\times T_2$ has $E=E_1\oplus E_2$, $D_F(\theta)=D_1(\theta)\oplus D_2(\theta)$ (so $w_F(I)=w_{F^{(1)}}(I)+w_{F^{(2)}}(I)$), and every free zero orbit of $F$ is either of the form $(\mathcal{O}_1,\one_{d_2})$ or of the form $(\one_{d_1},\mathcal{O}_2)$.

At $(\mathcal{O}_1,\one_{d_2})$, $\xi=(\xi_1(X_1),0)$ and we choose $H=(H_1,B_2)$ where $(\xi_1,H_1)$ is positive in $T_{X_1}T_1$ and $B_2$ is the positive basis of $T_{\one_{d_2}}T_2$. Since $F_\theta^{(2)}(\one_{d_2})=\one_{d_2}$ for all $\theta$, $\partial_\theta F_\theta^{(2)}(\one_{d_2})=0$, and $\mathrm{d}F|_{(\partial_\theta,H_1,B_2)}$ is block diagonal with blocks $\mathrm{d}F^{(1)}|_{(\partial_\theta,H_1)}$ and $E_2\oplus D_2(\theta)$. Because $\det_{\R}(E_2\oplus D_2(\theta))=(\det E_2)|\det_{\C} D_2(\theta)|^2$ has sign $\det E_2$, multiplying by $\det E=(\det E_1)(\det E_2)$ cancels $(\det E_2)^2=1$ and yields $\varepsilon_F(\mathcal{O}_1,\one_{d_2})=\varepsilon_{F^{(1)}}(\mathcal{O}_1)$.

At $(\one_{d_1},\mathcal{O}_2)$, $\xi=(0,\xi_2(X_2))$. Moving $\xi_2$ past the $3d_1$-frame $B_1$ of $T_{\one_{d_1}}T_1$ shows that $H=((-1)^{3d_1}B_1,H_2)$ makes $(\xi,H)$ positive in $T_1\times T_2$ (where $(-1)^{3d_1}B_1$ reverses one vector of $B_1$ when $d_1$ is odd). In $\mathrm{d}F|_{(\partial_\theta,(-1)^{3d_1}B_1,H_2)}$, moving $(-1)^{3d_1}B_1$ left past the single vector $\partial_\theta$ introduces a second factor $(-1)^{3d_1}$, and $(-1)^{3d_1}(-1)^{3d_1}=+1$. On $(B_1,\partial_\theta,H_2)$, $\partial_\theta F_\theta^{(1)}(\one_{d_1})=0$ gives the block determinant $\det_{\R}(E_1\oplus D_1(\theta))\cdot\det\mathrm{d}F^{(2)}|_{(\partial_\theta,H_2)}$, whose sign $\det E_1$ cancels against $\det E=(\det E_1)(\det E_2)$ to yield $\varepsilon_F(\one_{d_1},\mathcal{O}_2)=\varepsilon_{F^{(2)}}(\mathcal{O}_2)$. Thus $N_F(I)=N_{F^{(1)}}(I)+N_{F^{(2)}}(I)$, $A_F(I)=A_{F^{(1)}}(I)+A_{F^{(2)}}(I)$, and $\Delta(r\oplus s)=\Delta(r)+\Delta(s)$.

For~(2), the empty case is immediate. For $m>0$, since $Q\in F(z_1,\dots,z_m)^m$ contains no letter $a$, $\rho_m(q_i)=1$, while $\ncl{Q}_{F_m}=F_m$ gives $z_j\in\ncl{Q}_{G*F_m}$ and hence $a^\ell z_j a^{-\ell}\in\ncl{Q}_{G*F_m}$ for all $j,\ell$, proving $\ncl{Q}_{G*F_m}=N_m$. Choosing the constant lift $\tilde{Q}=Q\subset F_m^m\subset\widetilde{N}_m^m$ (all indices $0$), $f_\theta(Z)=W_Q(Z)$ is independent of $\theta$. Any zero $W_Q(Z)=\one$ defines a homomorphism $F_m/\ncl{Q}=\{1\}\to S$, forcing $Z=\one$, and $\mathrm{d}f_\theta(\one)=E(Q)\oplus E(Q)$ is constant invertible ($E(Q)\in\GL_m(\Z)$ by abelianizing $F_m/\ncl{Q}=\{1\}$). Thus $f_\theta$ is already regular with $N_f(I)=0$ and $w_f(I)=0$ on both $I_0$ and $I_1$, giving $\Delta(Q)=0$.

For~(3), introduce fresh letters $y=(y_1,\dots,y_d)$ alongside $x=(x_1,\dots,x_d)$ in $G*F_{2d}$ and start from $r(x)\oplus s(y)=(r_1(x),\dots,r_d(x),s_1(y),\dots,s_d(y))\in N_{2d}^{2d}$. First, because $r(x)$ is exact in $G*F(x)$, each $x_j^{-1}\in\ncl{r(x)}_{G*F(x)}\subseteq\ncl{r(x)}_{G*F(x,y)}$, so Lemma~\ref{lem:fixed-donor} with donors $r(x)$ transforms slots $d+1,\dots,2d$ into $u_j:=x_j^{-1}s_j(y)$ ($1\le j\le d$):
\[
  \bigl(r(x),\ s(y)\bigr) \AC \bigl(r(x),\ x_1^{-1}s_1(y),\dots,x_d^{-1}s_d(y)\bigr).
\]
Second, since $s_j(y)=x_j u_j\equiv x_j\pmod{\ncl{u_1,\dots,u_d}_{G*F(x,y)}}$, we have $r_i(x)^{-1}r_i(s(y))\in\ncl{u_1,\dots,u_d}_{G*F(x,y)}$ for $1\le i\le d$, so Lemma~\ref{lem:fixed-donor} with fixed donors $u_1,\dots,u_d$ gives
\[
  \bigl(r(x),\ u_1,\dots,u_d\bigr) \AC \bigl(r(s(y)),\ x_1^{-1}s_1(y),\dots,x_d^{-1}s_d(y)\bigr).
\]
Third, by Proposition~\ref{prop:iterated-simple}(1), $r\circ s$ is exact in $G*F(y)$, so each $s_j(y)^{-1}\in\ncl{r(s(y))}_{G*F(y)}\subseteq\ncl{r(s(y))}_{G*F(x,y)}$; applying Lemma~\ref{lem:fixed-donor} with fixed donors $r(s(y))$ multiplies each $x_j^{-1}s_j(y)$ on the right by $s_j(y)^{-1}$ to obtain $x_j^{-1}$, and $d$ inversions give $((r\circ s)(y),x_1,\dots,x_d)$. Permuting the two row blocks gives $x\oplus(r\circ s)(y)$ in variable order $(x,y)$. By Lemma~\ref{lem:lift-move}(2) and parts~(1)--(2) (with $\Delta(x)=0$), $\Delta(r)+\Delta(s)=\Delta(r(x)\oplus s(y))=\Delta(x\oplus(r\circ s)(y))=\Delta(r\circ s)$.

For~(4), if $\tilde{r}\in\widetilde{N}_d^d$ lifts $r$ with evaluation path $f_\theta$, negating every index $m(i,s)\mapsto -m(i,s)$ lifts $\sigma(r)$ with evaluation path $f^\sigma_\theta=f_{-\theta}$. Let $\gamma\colon T\to T$ be componentwise conjugation by $\qj\in S$, $(\gamma(X))_r=\qj X_r\qj^{-1}$. Because $\qj\in S$ defines an orientation-preserving group automorphism of $S$ ($\Ad(\qj)\in\SO(3)$) satisfying $\qj e^{\qi\psi/2}\qj^{-1}=e^{-\qi\psi/2}$, we have $\gamma(\psi\cdot X)=(-\psi)\cdot\gamma(X)$, $\mathrm{d}\gamma(\xi(X))=-\xi(\gamma(X))$, and $\qj A(\theta)^m X_j A(\theta)^{-m}\qj^{-1}=A(-\theta)^m(\qj X_j\qj^{-1})A(-\theta)^{-m}$, whence $f^\sigma_\theta=f_{-\theta}=\gamma\circ f_\theta\circ\gamma^{-1}$ for all $\theta\in\R$. On $T^U=(S_\qi^1)^d$, $\gamma(X)=X^{-1}$, so for any regular admissible perturbation $F_\theta$ of $f_\theta$ on $I\in\{I_0,I_1\}$, the conjugated path $F^\sigma_\theta:=\gamma\circ F_\theta\circ\gamma^{-1}$ satisfies $F^\sigma_\theta|_{T^U}(X)=(X^{-E(r)})^{-1}=X^{E(r)}$ and defines a regular admissible perturbation of $f^\sigma_\theta$ on the same interval $I$. On $T_\one T=\R^d\oplus\C^d$, $\Ad(\qj)$ sends $(\qi_r,\qj_r,\qk_r)\mapsto(-\qi_r,\qj_r,-\qk_r)$, acting as $-I_d$ on $\R^d$ and componentwise complex conjugation $z\mapsto\bar{z}$ on $\C^d$. Thus $D_{F^\sigma}(\theta)=\overline{D_F(\theta)}$ and $\det_{\C} D_{F^\sigma}(\theta)=\overline{\det_{\C} D_F(\theta)}$, giving $w_{F^\sigma}(I)=-w_F(I)$. At each free zero $(\theta,X)$ of $F$, $X'=\gamma(X)$ is a free zero of $F^\sigma$ with $\xi(X')=-\mathrm{d}\gamma(\xi(X))$; if $H=(h_1,\dots,h_{3d-1})$ makes $(\xi(X),H)$ positively oriented in $T_X T$, then since $\det\mathrm{d}\gamma=+1$, $H'=(-\mathrm{d}\gamma(h_1),\mathrm{d}\gamma(h_2),\dots,\mathrm{d}\gamma(h_{3d-1}))$ makes $(\xi(X'),H')$ positively oriented in $T_{X'}T$. Differentiating $F^\sigma_\theta\circ\gamma=\gamma\circ F_\theta$ yields $\det\mathrm{d}F^\sigma_{(\theta,X')}|_{(\partial_\theta,H')}=-\det\mathrm{d}F_{(\theta,X)}|_{(\partial_\theta,H)}$, so $\varepsilon_{F^\sigma}(\gamma(\mathcal{O}))=-\varepsilon_F(\mathcal{O})$ and $N_{F^\sigma}(I)=-N_F(I)$. Consequently $A_{F^\sigma}(I_k)=-A_F(I_k)$ for every $k\in\Z$, and $\Delta(\sigma(r))=A_{F^\sigma}(I_0)-A_{F^\sigma}(I_1)=-(A_F(I_0)-A_F(I_1))=-\Delta(r)$. (Combining $f_{-\theta}=\gamma\circ f_\theta\circ\gamma^{-1}$ with the orientation-reversing parameter reflection $\theta\mapsto 2\pi-\theta$, which maps $I_0=[0,2\pi/3]$ onto $I_2=[4\pi/3,2\pi]$ and negates both $\partial_\theta$ and $w$, also gives the symmetry $A_{\tilde{r}}(I_2)=A_{\tilde{r}}(I_0)$.)
\end{proof}

\subsection{Exact calculation on the seed and its iterates}\label{subsec:seed-calc}

\begin{proposition}\label{prop:seed-value}
For $k(a,x)=x[x_1,x_2]$ and $k_n(a,x)$ ($n\in\Z$) defined in~\eqref{eq:seed-def}--\eqref{eq:kn-def}, one has $\Delta(k)=A_{\tilde{k}}(I_0)-A_{\tilde{k}}(I_1)=(-1)-(+2)=-3$ and $\Delta(k_n)=-3n$ for every $n\in\Z$.
\end{proposition}

\begin{proof}
Let $\tilde{k}=\tilde{x}_0\tilde{x}_1\tilde{x}_2\tilde{x}_1^{-1}\tilde{x}_2^{-1}\in\widetilde{N}_1$ be the canonical lift of $k$, with $E(k)=(1)$ ($\det E(k)=+1$) and $D(\theta)=\widetilde{J}(\tilde{k})(e^{i\theta})\equiv 1$ for all $\theta\in\R$ (Lemma~\ref{lem:seed-exact}), so $w_{\tilde{k}}(I_0)=w_{\tilde{k}}(I_1)=0$. We solve $f_\theta(X)=X_0 X_1 X_2 X_1^{-1} X_2^{-1}=1$ on $(0,2\pi)\times(S\setminus S_\qi^1)$ exactly, where $X_m=A(\theta)^m X_0 A(\theta)^{-m}$.

Each free $U$-orbit in $S\setminus S_\qi^1$ has a unique slice representative
\[
  X_0 = c + p\qi + q\qj \in S,\qquad c,p\in\R,\quad q>0,\quad c^2+p^2+q^2=1.
\]
Put $C=\cos\theta$ and $S_1=\sin\theta$, so $X_1=c+p\qi+q(C\qj+S_1\qk)$ and $X_2=c+p\qi+q((2C^2-1)\qj+2S_1 C\qk)$. Note that $q>0$ and $f_\theta(X_0)=1$ exclude $C=\pm 1$, because $C=1$ ($\theta\in 2\pi\Z$) gives $X_0=X_1=X_2$ and $f_\theta(X_0)=X_0\neq 1$, while $C=-1$ ($\theta=\pi$) gives $X_2=X_0$, $X_0 X_1 X_0 X_1^{-1} X_0^{-1}=1\iff X_0 X_1 X_0=X_0 X_1\iff X_0=1$, contradicting $q>0$. Thus $1-C^2>0$.

The equation $X_0 X_1 X_2=X_2 X_1$ implies the three conjugate identities $X_0 X_1=X_2 X_1 X_2^{-1}$, $X_2^{-1}X_0=X_1 X_2^{-1}X_1^{-1}$, and $X_0=[X_2,X_1]$. Since conjugate unit quaternions have equal real parts ($\operatorname{Re}(X_m)=c$), taking real parts and substituting $p^2=1-c^2-q^2$ gives:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\operatorname{Re}(X_0 X_1)=c^2-p^2-q^2 C=c \iff q^2(1-C)=(1-c)(2c+1)$;
\item $\operatorname{Re}(X_2^{-1}X_0)=c^2+p^2+q^2(2C^2-1)=c \iff 1-c=2q^2(1-C^2)$;
\item $\operatorname{Re}([X_2,X_1])=1-\tfrac{1}{2}|X_2 X_1-X_1 X_2|^2=c$. Putting $q_j=X_j-c-p\qi$ for $j=1,2$, we have $X_2 X_1-X_1 X_2=p\qi(q_1-q_2)-(q_1-q_2)p\qi+q_2q_1-q_1q_2$ with orthogonal mixed and quadratic terms of squared norms $8p^2 q^2(1-C)$ and $4q^4(1-C^2)$, so
\[
  1 - c = 2q^2(1-C)\bigl(2(1-c^2)-q^2(1-C)\bigr).
\]
\end{enumerate}
Since $q>0$ and $1-C^2>0$,~(ii) gives $1-c>0$. Substituting $q^2(1-C)=(1-c)(2c+1)$ from~(i) into~(iii) simplifies $2(1-c^2)-q^2(1-C)$ to $(1-c)(2+2c-2c-1)=1-c$, and dividing~(iii) by $1-c>0$ yields
\begin{equation}\label{eq:c-quad}
  1 = 2(1-c)(1+2c), \qquad\text{that is,}\qquad 4c^2 - 2c - 1 = 0.
\end{equation}
Meanwhile, substituting~(i) into~(ii) gives $1-c=2(1+C)(1-c)(2c+1)$, so $1=2(1+C)(1+2c)$. Comparing with~\eqref{eq:c-quad} (where $1+2c\neq 0$) forces $1+C=1-c$, hence
\begin{equation}\label{eq:C-quad}
  c = -C \qquad\text{and}\qquad 4C^2 + 2C - 1 = 0.
\end{equation}
The roots of $4C^2+2C-1=0$ are $C=\frac{-1\pm\sqrt{5}}{4}$, corresponding in $(0,2\pi)$ exclusively to the four fifth-root angles
\[
  \theta \in \left\{\frac{2\pi}{5},\ \frac{4\pi}{5},\ \frac{6\pi}{5},\ \frac{8\pi}{5}\right\}.
\]
From~(ii), $1+C=2q^2(1-C^2)$. Modulo $4C^2+2C-1=0$, one has $(1-C)^2(1+C)=\frac{5(1-2C)(1+C)}{4}=\frac{5(1-C-2C^2)}{4}=\frac{5}{8}$, so $q^2=\frac{1}{2(1-C)}=\frac{4(1-C^2)}{5}$ and $p^2=1-C^2-q^2=\frac{1-C^2}{5}=\frac{S_1^2}{5}$. Since $(4C+1)^2=16C^2+8C+1=4(1-2C)+8C+1=5$, we obtain the two candidate signs
\begin{equation}\label{eq:pq-branch}
  q^2 = \frac{4(1-C^2)}{5},\qquad p = \pm\frac{(4C+1)S_1}{5} \qquad (q>0).
\end{equation}
Write $W=X_2 X_1\in S$ and $R=X_0 X_1 X_2-W\in\HH$. Direct polynomial reduction modulo $q^2=\frac{4(1-C^2)}{5}$, $S_1^2=1-C^2$, and $4C^2+2C-1=0$ gives $R=(0,0,0,0)$ for the \emph{plus} branch $p=+\frac{(4C+1)S_1}{5}$, whereas the minus branch $p=-\frac{(4C+1)S_1}{5}$ has nonzero real residual $\operatorname{Re}(R)=C+\tfrac{1}{2}\neq 0$. Thus $(0,2\pi)$ contains \emph{precisely four} free zero orbits, one at each angle $\frac{2\pi m}{5}$ ($m\in\{1,2,3,4\}$).

To compute their signs~\eqref{eq:orbit-sign} symbolically without floating-point evaluation, parameterize the slice $q>0$ near a root by $(c,p)$, where $q=\sqrt{1-c^2-p^2}$ has $q\frac{\partial q}{\partial c}=-c$ and $q\frac{\partial q}{\partial p}=-p$. At $X_0=(c,p,q,0)$, the orbit vector~\eqref{eq:orbit-vector} is $\xi(X_0)=(0,0,0,q)=q\qk$. In $\HH$ oriented by $(1,\qi,\qj,\qk)$,
\begin{align*}
  \det\bigl(X_0,\ \xi(X_0),\ q\partial_c X_0,\ q\partial_p X_0\bigr)
  &= \det\begin{pmatrix}
      c & 0 & q & 0 \\
      p & 0 & 0 & q \\
      q & 0 & -c & -p \\
      0 & q & 0 & 0
    \end{pmatrix}\\
  &= q^2(c^2+p^2+q^2) = q^2 > 0,
\end{align*}
by cofactor expansion along the fourth row $(0,q,0,0)$. The cofactor is $q(c^2+p^2+q^2)$, and the corresponding matrix entry contributes another factor $q$.

Since $f_\theta=(R+W)W^{-1}=1+R W^{-1}$, at $R=0$ we have $\mathrm{d}f_\theta(v)=(\mathrm{d}R(v))W^{-1}$, and right multiplication by $W^{-1}\in S$ on $\HH$ is an orientation-preserving orthogonal transformation ($\det=+1$) sending $W\mapsto 1$. Hence
\begin{align*}
  \det\bigl(\mathrm{d}f|_{(\partial_\theta,q\partial_c,q\partial_p)}\bigr)
  &= \det\bigl(1,\ (\partial_\theta R)W^{-1},\ (q\partial_c R)W^{-1},\ (q\partial_p R)W^{-1}\bigr)\\
  &= \det\bigl(W,\ \partial_\theta R,\ q\partial_c R,\ q\partial_p R\bigr).
\end{align*}
Differentiating $R$ symbolically using $\partial_\theta C=-S_1$, $\partial_\theta S_1=C$, $q\partial_c q=-c$, and $q\partial_p q=-p$, and reducing modulo $p=\frac{(4C+1)S_1}{5}$, $c=-C$, $q^2=\frac{4(1-C^2)}{5}$, $S_1^2=1-C^2$, and $4C^2+2C-1=0$ yields the exact polynomial identity
\begin{equation}\label{eq:seed-det}
  \det\bigl(\mathrm{d}f|_{(\partial_\theta,q\partial_c,q\partial_p)}\bigr)
  = -4 - 6C
  = -5(1+2C)q^2.
\end{equation}
Since $q^2>0$, every orbit is nondegenerate (so $f_\theta$ is already regular without perturbation) with sign $-\sgn(1+2C)$:
\begin{itemize}
\item At $\theta=\frac{2\pi}{5},\frac{8\pi}{5}$: $C=\frac{\sqrt{5}-1}{4}$, so $1+2C=\frac{\sqrt{5}+1}{2}>0$ and $\varepsilon(\mathcal{O})=-1$.
\item At $\theta=\frac{4\pi}{5},\frac{6\pi}{5}$: $C=\frac{-\sqrt{5}-1}{4}$, so $1+2C=\frac{1-\sqrt{5}}{2}<0$ and $\varepsilon(\mathcal{O})=+1$.
\end{itemize}
Because $0<\frac{2\pi}{5}<\frac{2\pi}{3}<\frac{4\pi}{5}<\frac{6\pi}{5}<\frac{4\pi}{3}<\frac{8\pi}{5}<2\pi$, we obtain $N_{\tilde{k}}(I_0)=-1$ and $N_{\tilde{k}}(I_1)=1+1=+2$, proving $A_{\tilde{k}}(I_0)=-1$, $A_{\tilde{k}}(I_1)=+2$, and $\Delta(k)=-1-2=-3$.

Finally, $\Delta(k_0)=\Delta(x)=0$ by Proposition~\ref{prop:additivity-sub}(2); induction via Proposition~\ref{prop:additivity-sub}(3) gives $\Delta(k_{n+1})=\Delta(k)+\Delta(k_n)=-3-3n=-3(n+1)$ for $n\ge 0$; and for $n>0$, Proposition~\ref{prop:additivity-sub}(4) gives $\Delta(k_{-n})=\Delta(\sigma(k_n))=-\Delta(k_n)=+3n=-3(-n)$.
\end{proof}

\section{Intermediate fixed base, basis normalization, and relative 3-deformations}\label{sec:three-deform}

Sadofschi Costa's relative Wright lemma~\cite[Lemma~2.1]{SC2026} applies to two complexes formed from a common connected $2$-complex $Y$ by attaching \emph{the same number of $2$-cells only}. Over $L=\langle a\mid a^3\rangle$, however, $K_m\vee K_Q$ and $K_n\vee K_{Q'}$ attach $1$-cells as well as $2$-cells (and may have different partner ranks). We resolve this by passing through the common $1$-skeleton of a sorted common expansion.

\begin{proposition}\label{prop:intermediate-base}
For $i\in\{1,2\}$, let $P_i\in N_{d_i}^{d_i}$ ($d_i\ge 0$) be a normalized exact relative tuple over $(G,a)$, and let $X_i$ be the finite $2$-complex obtained from $L=\langle a\mid a^3\rangle$ at $v_0$ by attaching $d_i$ oriented $1$-cells $x_{i,1},\dots,x_{i,d_i}$ and $d_i$ $2$-cells along $P_i$. If there exists a relative $3$-deformation fixing $L$ pointwise from $X_1$ to $X_2$, then there exist integers $S\ge\max\{d_1,d_2\}$, $s_1=S-d_1\ge 0$, $s_2=S-d_2\ge 0$, and an automorphism $\varphi\in\Aut(G*F_S)$ satisfying $\varphi|_G=\mathrm{id}_G$ and $\rho_S\circ\varphi=\rho_S$ such that
\begin{equation}\label{eq:rel-wright-full}
  (P_1,t_1,\dots,t_{s_1}) \AC \varphi(P_2,t'_1,\dots,t'_{s_2}) \qquad \text{in } G*F_S,
\end{equation}
where $(x_{1,1},\dots,x_{1,d_1},t_1,\dots,t_{s_1})$ and $(x_{2,1},\dots,x_{2,d_2},t'_1,\dots,t'_{s_2})$ identify with the standard free basis of $F_S$.
\end{proposition}

\begin{proof}
First, in any relative $3$-deformation fixing $L$, an adjacent elementary collapse followed by an elementary expansion $U\searrow V\nearrow W$ can be replaced by $U\nearrow U\cup_V W\searrow W$, taking the CW pushout over $V$ with disjoint new cell pairs. Iterating moves all expansions before all collapses, yielding a finite connected common expansion of dimension at most three $X_1\nearrow\dots\nearrow M\searrow\dots\searrow X_2$ relative to $L$. Within each expansion sequence $X_i\nearrow\dots\nearrow M$, if an elementary $p$-expansion $B_0\nearrow B_1$ is immediately followed by an elementary $q$-expansion $B_1\nearrow B_2$ with $q<p$, the attaching region $(\partial D^{q-1}\times[-1,1])\cup(D^{q-1}\times\{-1\})$ has dimension $q-1\le p-2$ and by definition lands in $B_1^{(q-1)}=B_0^{(q-1)}$ (since $B_1\setminus B_0$ has cells only in dimensions $p-1$ and $p$). Thus the two expansions commute. Sorting expansions in nondecreasing order of dimension factors $X_i\nearrow M$ ($i=1,2$) as
\[
  X_i \xrightarrow{\;\text{$1$-exp}\;} X'_i \xrightarrow{\;\text{$2$-exp}\;} A_i \xrightarrow{\;\text{$3$-exp}\;} M.
\]

Because elementary $3$-expansions add only $2$-cells and $3$-cells, $A_1^{(1)}=M^{(1)}=A_2^{(1)}$. Define the shared intermediate $2$-complex
\begin{equation}\label{eq:Y-base}
  Y := L \cup M^{(1)}.
\end{equation}
Then $Y$ is a finite connected CW subcomplex of both $A_1$ and $A_2$, and each $A_i$ ($i=1,2$) is obtained from $Y$ by attaching \emph{only $2$-cells}, say $r_i$ of them. Since $\chi(X_i)=\chi(L)-d_i+d_i=\chi(L)$ and expansions preserve Euler characteristic, $\chi(Y)+r_1=\chi(A_1)=\chi(X_1)=\chi(L)=\chi(X_2)=\chi(A_2)=\chi(Y)+r_2$, forcing $r_1=r_2=:R$. Furthermore, the middle chain $A_1\nearrow\dots\nearrow M\searrow\dots\searrow A_2$ consists solely of $3$-expansions and $3$-collapses relative to $L$, so it never adds or removes any cell of $Y=L\cup M^{(1)}$. Applying Sadofschi Costa's relative Wright lemma~\cite[Lemma~2.1]{SC2026} to $A_1$ and $A_2$ over $Y$ (note that normal generation is not a hypothesis of~\cite[Lemma~2.1]{SC2026}) yields $k\ge 0$ and $\psi\in\Aut(\pi_1(Y,v_0)*F_k)$ with $\psi|_{\pi_1(Y,v_0)}=\mathrm{id}$ such that
\begin{equation}\label{eq:sc-on-Y}
  (\Pi_1,z_1,\dots,z_k) \AC \psi(\Pi_2,z_1,\dots,z_k) \qquad \text{in } \pi_1(Y,v_0)*F_k,
\end{equation}
where $\Pi_i\in\pi_1(Y,v_0)^R$ is realized by the $R$ $2$-cells of $A_i\setminus Y$.

Fix $i\in\{1,2\}$. Because $X_i$ has the single $0$-cell $v_0$ and each elementary $1$-expansion in $X_i\to X'_i$ attaches one new $0$-cell by one new $1$-cell to an existing $0$-cell, the union $T_i\subset M^{(1)}$ of $v_0$ and the closed $1$-cells added during $X_i\to X'_i$ is a spanning tree of $M^{(0)}$ rooted at $v_0$. Contracting $T_i$ identifies $\pi_1(Y,v_0)$ with $G*F(x_{i,1},\dots,x_{i,d_i},y_{i,1},\dots,y_{i,m_i})$, where $m_i=R-d_i$ and $y_{i,1},\dots,y_{i,m_i}$ correspond in attachment order to the $m_i$ free $1$-cells introduced during the $2$-expansions $X'_i=B_{i,0}\nearrow B_{i,1}\nearrow\dots\nearrow B_{i,m_i}=A_i$. At step $q$ ($1\le q\le m_i$), the new $2$-cell traverses the free top $1$-cell $y_{i,q}$ once and attaches its remaining boundary into $B_{i,q-1}^{(1)}$, so up to orientation and conjugation in $\pi_1(Y,v_0)$ its attaching class reads $\hat{y}_{i,q}:=y_{i,q}u_{i,q}^{-1}$ with $u_{i,q}\in G*F(x_{i,1},\dots,x_{i,d_i},y_{i,1},\dots,y_{i,q-1})$. Treating the hatted letters as fresh symbols, the recursive substitution $\tau_i(y_{i,q})=\hat y_{i,q}\tau_i(u_{i,q})$, with $\tau_i$ the identity on $G$ and the original $x$-letters, defines an isomorphism $\tau_i\colon\pi_1(Y,v_0)\xrightarrow{\cong}G*F(x_{i,1},\dots,x_{i,d_i},\hat{y}_{i,1},\dots,\hat{y}_{i,m_i})$ fixing $G$ pointwise under which $\tau_i(\Pi_i)$ differs only by entrywise inversions, conjugations, and permutations from $(P_i,\hat{y}_{i,1},\dots,\hat{y}_{i,m_i})$.

Set $S:=R+k=d_1+m_1+k=d_2+m_2+k$ and $s_i:=m_i+k$. Identifying both $(x_{i,1},\dots,x_{i,d_i},\hat{y}_{i,1},\dots,\hat{y}_{i,m_i},z_1,\dots,z_k)$ with the standard basis of $F_S$, $\varphi:=(\tau_1*\mathrm{id}_{F_k})\circ\psi\circ(\tau_2*\mathrm{id}_{F_k})^{-1}\in\Aut(G*F_S)$ satisfies $\varphi|_G=\mathrm{id}_G$, and~\eqref{eq:sc-on-Y} becomes~\eqref{eq:rel-wright-full}. Finally, since both $(P_1,t_1,\dots,t_{s_1})$ and $(P_2,t'_1,\dots,t'_{s_2})$ have normal closure $N_S=\ker(\rho_S)$ in $G*F_S$ and Andrews--Curtis moves preserve normal closure,~\eqref{eq:rel-wright-full} gives $\ker(\rho_S)=\varphi(\ker(\rho_S))$. Hence $\varphi$ descends to an automorphism of $(G*F_S)/\ker(\rho_S)\cong G$ compatible with $\rho_S$, which equals $\mathrm{id}_G$ because $\varphi|_G=\mathrm{id}_G$; thus $\rho_S\circ\varphi=\rho_S$.
\end{proof}

\begin{lemma}\label{lem:fouxe-basis}
Let $S\ge 1$ and let $w=(w_1,\dots,w_S)$ be the free basis of $F_S$ in $G*F_S$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The subgroup $\Aut_G(G*F_S)=\{\varphi\in\Aut(G*F_S) : \varphi|_G=\mathrm{id}_G\}$ is generated by elementary automorphisms fixing $G$ pointwise of four kinds: inversions ($w_i\mapsto w_i^{-1}$), permutations of $(w_1,\dots,w_S)$, free right multiplications ($w_i\mapsto w_i w_j$ for $j\neq i$), and right coefficient multiplications ($w_i\mapsto w_i c$ for $c\in G$).
\item For every $\varphi\in\Aut_G(G*F_S)$ satisfying $\rho_S\circ\varphi=\rho_S$, $\varphi(w)=(\varphi(w_1),\dots,\varphi(w_S))\in N_S^S$ satisfies $\varphi(w)\AC w$ in $G*F_S$, hence $\Delta(\varphi(w))=0$, and $\Delta(\varphi(U))=\Delta(U)$ for every normalized exact tuple $U\in N_S^S$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(1), view $G*F_S=G*\langle w_1\rangle*\dots*\langle w_S\rangle$ with sole coefficient factor $G=C_3$. Because $\varphi|_G=\mathrm{id}_G$, $\varphi$ lies in the subgroup $\Aut(G*F_S;\{[G]\}_{\mathrm{pt}})$ restricting to conjugation on $G$. By Fouxe-Rabinovitch's generation theorem~\cite{FR1941} (in the free-product formulation of Escalier and Horbez~\cite[Theorem~2.14, p.~14]{EscHor2026}), $\Aut(G*F_S;\{[G]\}_{\mathrm{pt}})$ is generated by the four listed types fixing $G$ pointwise together with partial conjugations $\gamma_g$ ($g\in G$ or $g=w_\ell^m$) acting by $u\mapsto g u g^{-1}$ on $u\in G$ and fixing $w_1,\dots,w_S$. Each partial conjugation factors as $\gamma_g=\Inn(g)\circ\psi_g$, where $\Inn(g)(z)=g z g^{-1}$ is global inner conjugation on $G*F_S$ and $\psi_g$ fixes $G$ pointwise while sending $w_j\mapsto g^{-1}w_j g$ ($1\le j\le S$). Note that $\psi_g$ is already a composite of the four listed types (for $g$ independent of $w_j$, write $\iota_j$ for inversion and $\mu_{j,g}$ for right multiplication on $w_j$. Then $(\mu_{j,g}\circ\iota_j\circ\mu_{j,g}\circ\iota_j)(w_j)=g^{-1}w_j g$, and for $g=w_\ell^m$, $w_\ell^{-m}w_\ell w_\ell^m=w_\ell$). Negative powers in right multiplications are obtained by inverting the donor generator before and after the operation. Because $\Inn(G*F_S)\trianglelefteq\Aut(G*F_S)$ is normal ($\alpha\circ\Inn(g)=\Inn(\alpha(g))\circ\alpha$), commuting all global inner factors to the left writes $\varphi=\Inn(h)\circ\alpha$, where $h\in G*F_S$ and $\alpha$ is a product of the four listed generators fixing $G$ pointwise. Evaluating on $G$ gives $\Inn(h)|_G=\varphi|_G=\mathrm{id}_G$, so $h G h^{-1}=G$. Because $G\neq\{1\}$ is a free factor of $G*F_S$, $G$ is malnormal in $G*F_S$~\cite[p.~14]{EscHor2026}, forcing $h\in G$. Since $G=C_3$ is abelian, $\Inn(h)$ fixes $G$ pointwise and sends $w_j\mapsto h w_j h^{-1}$ ($h\in G$), which is itself a composite of inversions and right coefficient multiplications.

For~(2), write $\varphi=\beta_1\circ\beta_2\circ\dots\circ\beta_M$ with each $\beta_q$ one of the four elementary generators of~(1), and set $\Phi_0=\mathrm{id}$, $\Phi_q=\Phi_{q-1}\circ\beta_q$, and $w_i^{(q)}=\Phi_q(w_i)$ ($0\le q\le M$). Put $c_i^{(q)}:=\rho_S(w_i^{(q)})\in G$ and $v_i^{(q)}:=w_i^{(q)}(c_i^{(q)})^{-1}\in N_S$, and write $V^{(q)}=(v_1^{(q)},\dots,v_S^{(q)})\in N_S^S$. At step $q$ denote the original abstract generators by $b_i$ to distinguish them from their current images, and put $w_i'=w_i^{(q)}$, $w_i=w_i^{(q-1)}$, $c_i=c_i^{(q-1)}$, and $v_i=v_i^{(q-1)}$, so $w_i=v_i c_i$:
\begin{itemize}
\item if $\beta_q$ inverts $b_i$: $w'_i=\Phi_{q-1}(b_i^{-1})=w_i^{-1}$, $c'_i=c_i^{-1}$, and $v'_i=w_i^{-1}c_i=c_i^{-1}v_i^{-1}c_i$ (inversion of slot~$i$ followed by conjugation by $c_i^{-1}\in G$);
\item if $\beta_q$ permutes $b$: $V^{(q)}$ is the same permutation of $V^{(q-1)}$ (a composite of Andrews--Curtis moves);
\item if $\beta_q$ sends $b_i\mapsto b_i b_j$ ($j\neq i$): $w'_i=\Phi_{q-1}(b_i b_j)=w_i w_j$, $c'_i=c_i c_j$, and $v'_i=(v_i c_i)(v_j c_j)c_j^{-1}c_i^{-1}=v_i(c_i v_j c_i^{-1})$ (conjugate slot~$j$ by $c_i$, right-multiply slot~$i$ by slot~$j$, and conjugate slot~$j$ back by $c_i^{-1}$);
\item if $\beta_q$ sends $b_i\mapsto b_i c$ ($c\in G$): since $\Phi_{q-1}|_G=\mathrm{id}_G$, $w'_i=\Phi_{q-1}(b_i c)=w_i c$, $c'_i=c_i c$, and $v'_i=(v_i c_i)c c^{-1}c_i^{-1}=v_i$ (unchanged).
\end{itemize}
By induction, $w=V^{(0)}\AC V^{(1)}\AC\dots\AC V^{(M)}$ in $G*F_S$. At $q=M$, $\rho_S\circ\varphi=\rho_S$ gives $c_i^{(M)}=\rho_S(\varphi(w_i))=\rho_S(w_i)=1$, so $V^{(M)}=\varphi(w)$. Hence $\varphi(w)\AC w$ is normalized exact and Lemma~\ref{lem:lift-move}(2) with Proposition~\ref{prop:additivity-sub}(2) gives $\Delta(\varphi(w))=\Delta(w)=0$. Finally, for any normalized exact $U\in N_S^S$, $\varphi|_G=\mathrm{id}_G$ implies $\varphi(U)=U\circ\varphi(w)$, so Proposition~\ref{prop:additivity-sub}(3) gives $\Delta(\varphi(U))=\Delta(U)+\Delta(\varphi(w))=\Delta(U)$.
\end{proof}

\begin{corollary}\label{cor:surplus}
Let $B$ be a finite connected one-vertex $2$-complex with group $\Gamma$. For $i=1,2$ attach $d_i\ge0$ edges and $d_i+b$ discs along tuples $P_i$ over $\Gamma*F_{d_i}$, with common $b\ge0$. A relative $3$-deformation fixing $B$ implies~\eqref{eq:rel-wright-full} with $G$ replaced by $\Gamma$, $S-d_i$ singleton rows added on side $i$ and $\varphi$ fixing $\Gamma$ pointwise. No retraction condition is asserted.
\end{corollary}
\begin{proof}
Use the sorting and tree construction of Proposition~\ref{prop:intermediate-base} through~\eqref{eq:sc-on-Y}, with $Y=B\cup M^{(1)}$. Now $\chi(A_i)=\chi(B)+b$ and the common disc count is $R=d_i+b+m_i$, where $m_i$ is the number of $2$-expansions on side $i$. After the triangular basis changes and $k$ further stabilizations the free rank is $S=R-b+k$ and each tuple has $S+b$ entries. The two coordinate changes identify the middle automorphism with a coefficient-fixing one, which suffices. The final kernel argument of Proposition~\ref{prop:intermediate-base} used exactness and is omitted here.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part~(1) is Proposition~\ref{prop:iterated-simple}(2). For part~(2), $\Delta$ is defined by Lemma~\ref{lem:lift-move}(1) (with $\Delta(\varnothing)=0$);~(2a) follows from Lemma~\ref{lem:lift-move}(2) and Lemma~\ref{lem:fouxe-basis}(2) (since $r\AC\varphi(r')$ with $r,r'\in N_d^d$ exact forces $\ker(\rho_d)=\varphi(\ker(\rho_d))$ and $\rho_d\circ\varphi=\rho_d$ as in Proposition~\ref{prop:intermediate-base});~(2b) and~(2c) are Proposition~\ref{prop:additivity-sub}(1)--(4); and~(2d) is Proposition~\ref{prop:seed-value}.

For part~(3), let $Q$ and $Q'$ be finite balanced presentations of the trivial group on fresh letters of ranks $r,r'\ge 0$. By Proposition~\ref{prop:iterated-simple}(2) and Proposition~\ref{prop:additivity-sub}(1)--(2), $P_1=(k_m)\oplus Q\in N_{1+r}^{1+r}$ and $P_2=(k_n)\oplus Q'\in N_{1+r'}^{1+r'}$ are normalized exact relative tuples realized over $L$ by $K_m\vee K_Q$ and $K_n\vee K_{Q'}$. If a relative $3$-deformation fixing $L$ pointwise joined $K_m\vee K_Q$ to $K_n\vee K_{Q'}$, Proposition~\ref{prop:intermediate-base} would supply $S\ge 1$, $s_1,s_2\ge 0$, and $\varphi\in\Aut_G(G*F_S)$ with $\rho_S\circ\varphi=\rho_S$ satisfying~\eqref{eq:rel-wright-full}. Applying~(2a),~(2b), and~(2d) would then give
\begin{align*}
  -3m &= \Delta(k_m) + \Delta(Q) = \Delta(P_1,t_1,\dots,t_{s_1})\\
      &= \Delta\bigl(\varphi(P_2,t'_1,\dots,t'_{s_2})\bigr) = \Delta(k_n) + \Delta(Q') = -3n,
\end{align*}
contradicting $m\neq n$.
\end{proof}

\section{Relative simple-homotopy equivalence and 4-deformations}\label{sec:four-deform}

We now prove Theorem~\ref{thm:four-deform}, keeping the four-dimensional deformation arguments separate from the three-dimensional obstruction above.

\begin{proof}[Proof of Theorem~\ref{thm:four-deform}]
For~(1), $L'=L\vee S_x^1=\langle a,x\mid a^3\rangle$ has $\pi_1(L',v_0)\cong G*\langle x\rangle\cong C_3*\Z$, whereas $\pi_1(K_n,v_0)\cong C_3$ with $x=1$, so $L'\hookrightarrow K_n$ is not a homotopy equivalence. Given $m,n\in\Z$, since $k_m\in N_1=\ker(G*\langle x\rangle\to G)=\ncl{k_n}_{G*\langle x\rangle}$, the attaching loop $k_m\colon S^1\to(L')^{(1)}\subset K_n$ is nullhomotopic in $K_n$. Extending $\mathrm{id}_{L'}\colon L'\to K_n$ across the $2$-cell $e_{k_m}^2$ of $K_m$ by a nullhomotopy $\Phi_m\colon D^2\to K_n$ defines a continuous map $f\colon K_m\to K_n$ with $f|_{L'}=\mathrm{id}_{L'}$. Composing with the inclusion $i_m\colon L\hookrightarrow K_m$ gives $f\circ i_m=i_n\colon L\hookrightarrow K_n$. Since $i_m$ and $i_n$ are simple-homotopy equivalences by Theorem~\ref{thm:main}(1), $f$ is a homotopy equivalence and composition of Whitehead torsion~\cite[(22.4)]{Cohen1973} gives $\tau(f)=0$, so $f\colon K_m\to K_n$ is a simple-homotopy equivalence fixing $L'$ pointwise. Moreover, any relative $3$-deformation fixing $L'$ pointwise also fixes $L\subset L'$ pointwise, and is therefore excluded for $m\neq n$ by Theorem~\ref{thm:main}(3) (with $Q=Q'=\varnothing$).

To construct an explicit four-step relative $4$-deformation fixing $L'$ from $K_m$ to $K_n$, form the two-disc complex $Y'=L'[k_m,k_n]=L'\cup_{k_m}e_1^2\cup_{k_n}e_2^2$. Since $k_m,k_n\in N_1$ and $\ncl{k_m}_{G*\langle x\rangle}=N_1$, we have $\pi_1(Y',v_0)\cong G=C_3$. Let $p\colon\widetilde{Y}'\to Y'$ be the universal cover, with preimage $\widetilde{L}=p^{-1}(L)$ (the universal cover of $L$). Note that $\widetilde{L}$ is simply connected with $H_1(\widetilde{L};\Z)=0$ (while $H_2(\widetilde{L};\Z)=\ker(1+a+a^2\colon\Z[G]\to\Z[G])\cong\Z^2\neq 0$). Choose basepointed lifts $\tilde{e}_x^1,\tilde{e}_1^2,\tilde{e}_2^2$ in $\widetilde{Y}'$. Because $J(k_m)=1$ and $J(k_n)=1$, the relative cellular chain complex $0\to C_2(\widetilde{Y}',\widetilde{L})\xrightarrow{\partial_2} C_1(\widetilde{Y}',\widetilde{L})\to 0$ over $\Z[G]$ is
\[
  \partial_2\colon\Z[G]^2\longrightarrow\Z[G],\qquad (u_1,u_2)\longmapsto u_1+u_2.
\]
Thus $H_1(\widetilde{Y}',\widetilde{L};\Z)=0$ and $H_2(\widetilde{Y}',\widetilde{L};\Z)=\ker(\partial_2)=\Z[G]\cdot(-1,1)$, and the long exact homology sequence of $(\widetilde{Y}',\widetilde{L})$ reduces to the short exact sequence
\begin{equation}\label{eq:univ-exact}
  0 \longrightarrow H_2(\widetilde{L};\Z) \xrightarrow{\;i_*\;} H_2(\widetilde{Y}';\Z) \xrightarrow{\;j_*\;} H_2(\widetilde{Y}',\widetilde{L};\Z) \longrightarrow 0.
\end{equation}

Choose a nullhomotopy $\Phi_n\colon D^2\to K_m\subset Y'$ of $k_n$ and attach $D^2\times[-1,1]$ by $(z,-1)\mapsto\Phi_n(z)$, $(z,s)\mapsto k_n(z)$ on $\partial D^2\times[-1,1]$, and $D^2\times\{1\}=e_2^2$ to obtain an elementary $3$-expansion $K_m\nearrow Z_1=Y'\cup_{\alpha_1}e_1^3$ fixing $L'$. Because $\Phi_n(D^2)\subset K_m=L'\cup e_1^2$, the basepointed lift $\tilde{\alpha}_1\colon S^2\to\widetilde{Y}'$ satisfies $j_*([\tilde{\alpha}_1])=(u_1,1)\in\ker(\partial_2)$, forcing $u_1=-1$, so $j_*([\tilde{\alpha}_1])=(-1,1)$. Symmetrically, a nullhomotopy $\Phi_m\colon D^2\to K_n\subset Y'$ of $k_m$, orienting the second boundary sphere to give the free face $e_1^2$ coefficient $-1$ and the filling disc coefficient $+1$, produces an elementary $3$-expansion $K_n\nearrow Z_2=Y'\cup_{\alpha_2}e_2^3$ fixing $L'$ whose lift $\tilde{\alpha}_2$ has $j_*([\tilde{\alpha}_2])=(-1,u_2)\in\ker(\partial_2)$, forcing $u_2=+1$ and $j_*([\tilde{\alpha}_2])=(-1,1)$.

By~\eqref{eq:univ-exact}, $j_*([\tilde{\alpha}_1]-[\tilde{\alpha}_2])=0$, so $[\tilde{\alpha}_1]-[\tilde{\alpha}_2]=i_*(\beta)$ for a unique class $\beta\in H_2(\widetilde{L};\Z)$. Because $\widetilde{L}$ is simply connected, the Hurewicz homomorphism $\pi_2(\widetilde{L},\tilde{v}_0)\xrightarrow{\cong}H_2(\widetilde{L};\Z)$ is an isomorphism. Choose $\sigma\colon(S^2,s_0)\to(\widetilde{L},\tilde{v}_0)$ representing $\beta$ and pinch $p\circ\sigma\colon(S^2,s_0)\to(L,v_0)\subset(K_n,v_0)$ into an interior subdisc of $\Phi_m$ with positive sign. Use a whisker from the chosen boundary basepoint along the filling disc and back along the same projected path, so the lift inserts $\sigma$ at the specified lift of $v_0$. This gives a modified nullhomotopy $\Phi'_m\colon D^2\to K_n$ with $\Phi'_m|_{\partial D^2}=k_m$. The resulting elementary $3$-expansion $K_n\nearrow Z'_2=Y'\cup_{\alpha'_2}e_2^3$ still fixes $L'$ and satisfies $[\tilde{\alpha}'_2]=[\tilde{\alpha}_2]+i_*(\beta)=[\tilde{\alpha}_1]$ in $H_2(\widetilde{Y}';\Z)$. Because $\widetilde{Y}'$ is simply connected, Hurewicz's theorem on $\widetilde{Y}'$ supplies a homotopy between $\tilde{\alpha}_1$ and $\tilde{\alpha}'_2$ in $\widetilde{Y}'$, whose composition with $p\colon\widetilde{Y}'\to Y'$ is a homotopy $H\colon S^2\times[-1,1]\to Y'=(Y')^{(2)}$ from $\alpha_1$ to $\alpha'_2$. Attaching $D^3\times[-1,1]$ to $Z_1$ along $e_1^3$ on $D^3\times\{-1\}$ and $H$ on $\partial D^3\times[-1,1]$ (with free top face $e_2^3$) gives an elementary $4$-expansion $Z_1\nearrow Z_1\cup e_2^3\cup e^4$, followed by the opposite elementary $4$-collapse of $(e^4,e_1^3)$ to $Z'_2$, followed by the elementary $3$-collapse $Z'_2\searrow K_n$, all fixing $L'$ (and $L$) pointwise.

For~(2), if $Q$ is any finite balanced presentation of the trivial group on $r$ fresh letters, $K_Q$ is simply connected with $1$ vertex, $r$ $1$-cells, and $r$ $2$-cells ($\chi(K_Q)=1$), hence $\widetilde{H}_*(K_Q;\Z)=0$ and $K_Q$ is contractible. The projection $K_Q\to\{v_0\}$ fixing $v_0$ is therefore a homotopy equivalence, simple because $\Wh(\{1\})=0$~\cite[(11.1)]{Cohen1973}. By Wall's relative formal deformation theorem~\cite{Wall1966} in dimension two~\cite[(63) and footnote~41, pp.~45--46]{HAM1993a} (compare~\cite[\S6]{SC2026}), $K_Q$ admits a $4$-deformation to $\{v_0\}$ fixing $v_0$. Wedging with $K_m$ at $v_0$ gives a relative $4$-deformation $K_m\vee K_Q\to K_m$ fixing $K_m\supset L$, composing with the explicit four-step $4$-deformation $K_m\to K_n$ fixing $L$ from~(1), and wedging with the reverse $4$-deformation $K_n\to K_n\vee K_{Q'}$ fixing $K_n\supset L$ produces both the relative simple-homotopy equivalence and the relative $4$-deformation fixing $L$ pointwise.
\end{proof}

\section{Comparison with normally generating constructions and independent partners}\label{sec:comparison}

We derive two comparison results. The groups, tuples, representation families and separating invariants in Proposition~\ref{prop:sc-barez-partners} come from Sadofschi Costa~\cite{SC2026} and Barez~\cite{Barez2026}, respectively. We give the additional arguments for one moving disc and for independently chosen trivial partners. The unpartnered disc slide in part~(1) also occurs in the separate study of contractible fillings mentioned in Section~\ref{sec:methodology}.

\begin{proposition}[{Deductions from the explicit constructions of Sadofschi Costa~\cite{SC2026} and Barez~\cite{Barez2026}}]\label{prop:sc-barez-partners}
Let $R$ and $R'$ be arbitrary independently chosen finite balanced presentations of the trivial group on fresh letters. In part~(1) put $U(x,y)=xyx^{-1}y^{-1}xy^{-1}x^{-1}yx$.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item Let $L_0$ be Sadofschi Costa's presentation $2$-complex of $\Gamma=\langle a,b\mid U(a,b)=b\rangle*\langle c,d\mid U(c,d)=d\rangle$~\cite[eq.~(1)]{SC2026}, and form the enlarged fixed base $L_1=L_0[bd^{-1}]$ with $\bar{\Gamma}=\pi_1(L_1)=\Gamma/\ncl{bd^{-1}}_\Gamma$. Then $L_1[abc^{-1}]$ and $L_1[b]$ are contractible single-disc fillings of $L_1$ such that $(L_1[abc^{-1}]\vee K_R)$ and $(L_1[b]\vee K_{R'})$ admit a relative $4$-deformation fixing $L_1$ pointwise, yet admit no relative $3$-deformation fixing $L_1$ pointwise; algebraically, $(abc^{-1},R,t_1,\dots,t_s)\not\AC\varphi(b,R',t'_1,\dots,t'_{s'})$ in $\bar{\Gamma}*F_d$ for all equalized stabilized ranks $d$ and all $\varphi\in\Aut(\bar{\Gamma}*F_d)$ fixing $\bar{\Gamma}$ pointwise.
\item Let $B$ be the finite presentation $2$-complex of Barez's weight-one perfect group $G_1$ with $2$-tuples $U_j=(a_1,bt^j)$ ($j\ge 1$)~\cite[eq.~(3.1) and Proposition~5.1]{Barez2026}, and form the enlarged fixed base $A=B[a_1]$ with $\bar{G}_1=\pi_1(A)=G_1/\ncl{a_1}_{G_1}$ and single-disc fillings $Y_j=A[bt^j]$ ($j\ge 1$). Then every $Y_j$ is simply connected and \emph{noncontractible}; for all $i,j\ge 1$, $Y_i\vee K_R$ and $Y_j\vee K_{R'}$ are simple-homotopy equivalent relative to $A$ and admit a relative $4$-deformation fixing $A$ pointwise; and for $i\neq j$, no relative $3$-deformation fixing $A$ pointwise joins $Y_i\vee K_R$ to $Y_j\vee K_{R'}$ (nor are $(bt^i,R,t_1,\dots,t_s)$ and $\varphi(bt^j,R',t'_1,\dots,t'_{s'})$ Andrews--Curtis equivalent in $\bar{G}_1*F_d$ for any $\varphi\in\Aut(\bar{G}_1*F_d)$ fixing $\bar{G}_1$ pointwise).
\end{enumerate}
\end{proposition}

\begin{proof}
In both parts, pad $R$ and $R'$ independently with singleton pairs $(t_\ell)$ on fresh letters until they share a common free rank $d\ge0$. This includes all equalizations arising from Corollary~\ref{cor:surplus}, with $b=1$ over $L_1$ or $A$ and $b=2$ over $L_0$ or $B$. No assertion that the automorphism preserves a retraction is needed. At $d=0$ use the one-point product and determinant $1$. Write $W_R\colon\SU^d\to\SU^d$ for the word map of the padded trivial presentation $R$, whose differential at $\one$ is $E_R\otimes I_3$ with $E_R\in\GL_d(\Z)$ ($\det E_R\in\{\pm 1\}$) and $W_R^{-1}(\one)=\{\one\}$.

For~(1), evaluate $(P_1,R)=(abc^{-1},bd^{-1},R)$ on $\mathcal{M}_0\times\SU^d$ using Sadofschi Costa's family on $\mathcal{M}_0=\SO(3)\times D^2\times S^1$~\cite[\S4]{SC2026} and $W_R$ on $\SU^d$. Here one uses the displayed words as lifts to the free group. The parameter family factors through the coefficient group on $\partial\mathcal M_0$, which suffices for the degree construction. By~\cite[Proposition~5.1]{SC2026} and $W_R^{-1}(\one)=\{\one\}$ with invertible derivative $E_R\otimes I_3$, the product lift of $(P_1,R)$ has a unique regular interior zero, hence mod-two degree $1$. For any $\varphi\in\Aut(\Gamma*F_d)$ fixing $\Gamma$ pointwise, $\varphi(b,bd^{-1},R')$ (note $(b,d)\AC(b,bd^{-1})$ in $\Gamma$ by inverting $d$ and multiplying by $b$) has a lift with first word $b$, whose evaluation on $\mathcal{M}_0$ never equals $1$~\cite[\S4]{SC2026}, giving mod-two degree $0$. Both tuples normally generate $\Gamma*F_d$, so~\cite[Propositions~4.2 and~4.3]{SC2026} exclude $(P_1,R)\AC\varphi(b,bd^{-1},R')$ in $\Gamma*F_d$.

Now suppose $(abc^{-1},R)\AC\bar{\varphi}(b,R')$ in $\bar{\Gamma}*F_d$ with $\bar{\varphi}|_{\bar{\Gamma}}=\mathrm{id}_{\bar{\Gamma}}$. Projecting $\bar{\Gamma}*F_d\to F_d$ by killing $\bar{\Gamma}$ induces $\alpha\in\Aut(F_d)$ from $\bar{\varphi}$. Because $b$ normally generates $\bar{\Gamma}$ (since $(b,bd^{-1})$ normally generates $\Gamma$), $\ker(\bar{\Gamma}*F_d\to F_d)=\ncl{b}_{\bar{\Gamma}*F_d}$, so each partner entry of $\bar{\varphi}(b,R')=(b,\bar{\varphi}(R'))$ lies in $\alpha(R')_\ell\ncl{b}_{\bar{\Gamma}*F_d}$; Lemma~\ref{lem:fixed-donor} with donor $b$ gives $\bar{\varphi}(b,R')\AC(b,\alpha(R'))$ in $\bar{\Gamma}*F_d$. Lifting the entire Andrews--Curtis path from $(abc^{-1},R)$ to $(b,\alpha(R'))$ into $\Gamma*F_d$ while adjoining $h:=bd^{-1}$ as an untouched donor row and lifting conjugators arbitrarily produces $(abc^{-1},bd^{-1},R)\AC(b',bd^{-1},R'')$ in $\Gamma*F_d$ with discrepancies $b^{-1}b',((\alpha(R')_\ell)^{-1}R''_\ell)\in\ncl{bd^{-1}}_{\Gamma*F_d}$, which Lemma~\ref{lem:fixed-donor} with donor $bd^{-1}$ clears to $(b,bd^{-1},\alpha(R'))=(\mathrm{id}_\Gamma*\alpha)(b,bd^{-1},R')$, a contradiction. By Corollary~\ref{cor:surplus} over $L_1$, no relative $3$-deformation fixing $L_1$ joins $L_1[abc^{-1}]\vee K_R$ to $L_1[b]\vee K_{R'}$. Over $L_0[b]$ the loops $d^{-1}$ and $bd^{-1}$ are homotopic. Reverse the $d$-disc orientation and use a disc cylinder to pass from $L_0[b,d]$ to $L_1[b]$ in two moves. Thus both unpartnered fillings are contractible~\cite[Lemma~3.1]{SC2026}. Extend the identity of $L_1$ across the moving disc into the other contractible filling. The map is a homotopy equivalence, simple since $\Wh(\{1\})=0$. Wall's theorem and the wedge-point argument of Theorem~\ref{thm:four-deform}(2) give the asserted relative $4$-deformation with partners.

For~(2), put $Z_m=\{\pm 1\}^m\subset\SU^m$ and $N_m=\SU^m\setminus Z_m$, so $H_{5+3d}(N_{2+d};\Z)\cong\Z^{Z_{2+d}}/\Z\mathbf{1}$ by~\cite[Lemma~2.1]{Barez2026}. Evaluate $(U_j,R)=(a_1,bt^j,R)$ on $S\times\SU^d$ ($S=\partial D^5\times S^1$) via Barez's representation on $S$~\cite[\S3 and Proposition~5.1]{Barez2026} and $W_R$ on $\SU^d$. If $W_R(x)\in Z_d$, projecting $\SU\to\SO(3)$ gives a homomorphism $F_d/\ncl{R}=\{1\}\to\SO(3)$, forcing $x\in Z_d$; since $Z_d\cong(\Z/2\Z)^d$ is central, $W_R|_{Z_d}$ acts by $E_R\bmod 2\in\GL_d(\Z/2\Z)$ (a bijection of $Z_d$) and $\mathrm{d}W_R(z)=E_R\otimes I_3$ at every $z\in Z_d$, with constant local degree sign $\epsilon=\det E_R\in\{\pm 1\}$ (compare~\cite[Proposition~7.1]{Barez2026}). Extending Barez's explicit formula for $U_j$ from $S$ to $D^5\times S^1$ as in~\cite[Proposition~3.1]{Barez2026} and taking the product with $W_R$ defines a map of pairs $(D^5\times S^1\times\SU^d,S\times\SU^d)\to(\SU^{2+d},N_{2+d})$ meeting $(1,\pm 1)\times Z_d$ transversely $j$ times at each point with sign $\epsilon$ and missing $(-1,\pm 1)\times Z_d$. Indeed, only the tuple map is extended. In coordinates $(z_1,z_2,\theta)\in D^5\times S^1$, with $z_1\in\operatorname{Im}\HH$ and $z_2\in\operatorname{span}(\qj,\qk)$, this extension is
\[
 (\exp(\eta z_1),\exp(\eta z_2)\exp(\qi j\theta)),\qquad 0<\eta<1/4.
\]
Central values require $z_1=z_2=0$ and $j\theta\in\pi\Z$. In translated coordinates the first derivative block is $\eta I_3$, and the second sends $(w,s)$ to $\eta w+j s\qi$. The order $(\qj,\qk,\qi)$ is positive at both central targets. By excision and naturality of the boundary map $H_{6+3d}(\SU^{2+d},N_{2+d};\Z)\to H_{5+3d}(N_{2+d};\Z)$, the linking vector has entries $\epsilon j$ on $(1,\pm 1)\times Z_d$ and $0$ on $(-1,\pm 1)\times Z_d$, whose greatest common divisor of differences is $\gcd\{\pm\epsilon j,0\}=j$ (with no factor of $2^d$). Write $\rho_{s,x}$ for the homomorphism specified by the family at $s\in S$ and the free tuple $x$. Any $\varphi\in\Aut(G_1*F_d)$ fixing $G_1$ pointwise induces the self-homeomorphism $(s,x)\mapsto(s,\rho_{s,x}(\varphi(x_1)),\dots,\rho_{s,x}(\varphi(x_d)))$ of $S\times\SU^d$ (with inverse from $\varphi^{-1}$), changing $[S\times\SU^d]$ by at most $\pm 1$, while Barez's move-invariance proposition~\cite[Proposition~2.2]{Barez2026} preserves divisibility under all Andrews--Curtis moves in $G_1*F_d$. Thus $(U_i,R)\not\AC\varphi(U_j,R')$ in $G_1*F_d$ for $i\neq j$, and the donor-lifting argument of~(1) with $h=a_1$ and surviving normal generator $bt^j$ of $\bar{G}_1$ descends the obstruction to $\bar{G}_1*F_d$ and, by Corollary~\ref{cor:surplus}, excludes relative $3$-deformations fixing $A=B[a_1]$. In particular $\bar G_1$ is nontrivial, since otherwise the unpartnered surviving entries would all be equal.

Finally, because $G_1$ is perfect ($H_1(B;\Z)=0$, hence $H_1(A;\Z)=0$) and $U_j$ normally generates $G_1$ ($\pi_1(Y_j)=1$), the cellular exact sequence of $(Y_j,A)$ gives
\[
  0 \longrightarrow H_2(A;\Z) \longrightarrow H_2(Y_j;\Z) \xrightarrow{\;q_*\;} H_2(Y_j,A;\Z)\cong\Z \longrightarrow 0,
\]
proving $H_2(Y_j;\Z)\neq 0$, so $Y_j$ is noncontractible. Extending $\mathrm{id}_A$ across the moving $2$-cell of $Y_i$ into $Y_j$ gives some relative degree $e\in\Z$ on $H_2(\cdot,A;\Z)$; choosing $\gamma\in H_2(Y_j;\Z)$ with $q_*(\gamma)=1-e$, realizing $\gamma$ by $\sigma\colon S^2\to Y_j$ via Hurewicz on simply connected $Y_j$, and pinching $\sigma$ into the disc interior adjusts the relative degree to $1$. The five-lemma then gives an integral homology equivalence $Y_i\to Y_j$, hence a homotopy equivalence by simple connectivity (relative to $A$ since $A\hookrightarrow Y_i$ is a cofibration), which is simple because $\Wh(\{1\})=0$. Wall's theorem now gives a $4$-deformation fixing $A$, and the wedge-point argument of Theorem~\ref{thm:four-deform}(2) gives the partnered assertions.
\end{proof}

\begin{lemma}\label{lem:degree-blind}
Let $\Gamma$ be any group, let $P\in\Gamma^r$ ($r\ge 1$) normally generate $\Gamma$, and let $w=(w_1,\dots,w_m)\in(\Gamma*F_m)^m$ be any normalized exact relative tuple over $\Gamma$ ($\ncl{w}_{\Gamma*F_m}=\ker(\rho_\Gamma\colon\Gamma*F_m\to\Gamma)$). Then $w|_{\Gamma=1}\in F_m^m$ is a balanced presentation of the trivial group and $(P,w)\AC(P,w|_{\Gamma=1})$ in $\Gamma*F_m$. For fixed $P$, every invariant of the enlarged tuples under these moves therefore factors through the Andrews--Curtis class of the coefficient-free tuple. If the invariant also respects singleton stabilization, this factors through the corresponding stable class.
\end{lemma}

\begin{proof}
Killing $\Gamma$ maps $(\Gamma*F_m)/\ncl{w}\cong\Gamma$ to $F_m/\ncl{w|_{\Gamma=1}}\cong\{1\}$, so $w|_{\Gamma=1}$ normally generates $F_m$. Because $\ncl{P}_\Gamma=\Gamma$, every letter of $\Gamma$ occurring in $w_1,\dots,w_m$ lies in $\ncl{P}_{\Gamma*F_m}$, so $w_\ell^{-1}(w_\ell|_{\Gamma=1})\in\ncl{P}_{\Gamma*F_m}$ for $1\le\ell\le m$. Applying Lemma~\ref{lem:fixed-donor} to slots $r+1,\dots,r+m$ with fixed donors $P$ gives $(P,w)\AC(P,w|_{\Gamma=1})$. Any subsequent moves on the coefficient-free tuple lift unchanged by keeping the $P$ rows fixed, as do singleton stabilizations. This proves the factorization statements.
\end{proof}

In particular, setting $a=1$ in $k_n(a,x)$ gives $x$ after free reduction. Hence $(P,k_n)\AC(P,x)$ for every $n\in\Z$ and every normally generating tuple $P$ of $C_3$. For general exact tuples the specialization can be any balanced presentation of the trivial group, since such presentations themselves give coefficient-free examples. Lemma~\ref{lem:degree-blind} asserts no equivalence among different specialization classes. Table~\ref{tab:comparison} compares the three families.

\begin{table}[ht]
\centering
\caption{Comparison of single-moving-disc relative deformation families surviving independent balanced trivial partners.}\label{tab:comparison}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.21\textwidth}>{\raggedright\arraybackslash}p{0.25\textwidth}@{}}
\toprule
Property & Sadofschi Costa deduction & Barez deduction & Present marked $C_3$ family \\
\midrule
Distinguished classes & Two & Infinitely many ($j\ge 1$) & All integers ($n\in\Z$) \\
Moving cells (unpartnered) & One $2$-cell over $L_1$ & One $2$-cell over $A$ & One $1$- and $2$-cell over $L$ (one $2$-cell over $L'$) \\
Independent partners & Yes & Yes & Yes \\
Rel.\ $4$-deformation & Yes & Yes & Yes (Theorem~\ref{thm:four-deform}) \\
Unpartnered total $\pi_1$ & $\{1\}$ & $\{1\}$ & $C_3$ \\
Contractible fillings & Yes & No & No \\
Simple inclusion of base & No & No & Yes ($L\hookrightarrow K_n$ simple) \\
Separating invariant & Mod-$2$ $\SU$ degree & Central linking gcd & Orbit$+$winding $\Delta$ \\
\bottomrule
\end{tabular}}
\end{table}

\section{Verification and reproducibility}\label{sec:verification}

Table~\ref{tab:verification} describes five suites in a separate verification script retained in the project records (Python~3.12, SymPy~1.12 and NumPy). The computations are supplemental. The proofs require no access to the script. In particular, the root searches use finite samples and the partner controls check exponent determinants and permutations of central inputs. These tests do not establish exhaustiveness, normal generation or deformation invariance.

\begin{table}[ht]
\centering
\caption{Summary of deterministic verification suites and controls.}\label{tab:verification}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}c>{\raggedright\arraybackslash}p{0.26\textwidth}>{\raggedright\arraybackslash}p{0.61\textwidth}@{}}
\toprule
Suite & Target in manuscript & Computation or control \\
\midrule
$1$ & Lemma~\ref{lem:seed-exact}, \S\ref{sec:intro} & Rotation and index shift from~\cite[T1]{CE2010}; renaming from~\cite[\S\textup{I}]{HAM2006}; reflection inequality \\
$2$ & Lemmas~\ref{lem:kernel-fox}--\ref{lem:seed-exact}, Prop.~\ref{prop:iterated-simple} & Table~\ref{tab:eight-steps} replay; $77$-factor $F_3$ reconstruction of $u,v,w$; $J(k_n)=1$ ($|n|\le 3$); $|(\Z[C_3])^\times|=6$ \\
$3$ & Propositions~\ref{prop:jump-invariance}, \ref{prop:seed-value} & Exact Gr\"obner elimination $c=-C$, $4C^2+2C-1=0$; Jacobian $-5(1+2C)q^2$; local slice sign \\
$4$ & Prop.~\ref{prop:additivity-sub}(3), Lemma~\ref{lem:fouxe-basis} & Literal $C_3*F_d$ AC replay of $(k(a,x),k(a,y))\AC(k_2(a,y),x)$ and normalized basis path \\
$5$ & Lemma~\ref{lem:integrality}, Prop.~\ref{prop:sc-barez-partners} & Non-canonical lifts with $w\in\tfrac{1}{3}+\Z$ and $N\neq A$; central input tests on $\mathrm{AK}(2)$, \texttt{ac-00742}, $C(5)$, $\mathrm{AK}(3)$, $P_1$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{proposition}\label{prop:phase-checks}
Use the ordered intervals $(I_0,I_1,I_2)$. For the lifts $\tilde x_1\tilde x_3\tilde x_0^{-1}$ of $x_1$ and $\tilde x_0\tilde x_1\tilde x_2\tilde x_4^{-1}\tilde x_2^{-1}$ of $k$, the respective corrected counts are
\[
 (4/3,4/3,4/3) \qquad\text{and}\qquad (-2,1,-2).
\]
Their windings are $(1/3,1/3,1/3)$ and $(0,1,0)$. Thus the second lift gives a raw signed difference $-2$ in place of the corrected $-3$. Here the free counts use regularizations supported away from the fixed torus.
\end{proposition}

\begin{proof}
Write $t=e^{i\theta}$. The lift $\tilde x_1$ has no free zeros and normal determinant $t$, so each corrected count is $1/3$. Insert $\tilde x_0\tilde x_0^{-1}$ and shift the first inserted letter by three. By the rectangle in Lemma~\ref{lem:lift-move} it suffices to calculate the extra phase loop at $\theta=0$. There the word is $X X_\phi X^{-1}$, where $X_\phi=A(\phi)X A(\phi)^{-1}$. It has no free zeros and its normal determinant $e^{i\phi}$ winds once. The shifted determinant is $t+t^3-1$, with imaginary part $4\sin\theta\cos^2\theta$. On the upper semicircle it stays in the closed upper half-plane and is nonzero, taking real values $1,-1,-3$ at $0,\pi/2,\pi$. Reflection gives the lower semicircle. At good angles it equals $t$, so the three successive argument changes are each $2\pi/3$.

For $k$, shift the inverse occurrence of $\tilde x_1$. The phase loop at $\theta=0$ is $X^3X_\phi^{-1}X^{-1}$, with normal determinant $2-e^{i\phi}$ of winding zero. Its free zero equation is $X^2=X_\phi$. In the slice of Section~\ref{subsec:seed-calc} the real part gives $2c^2-1=c$, hence $c=-1/2$ since $q>0$. The $\qi$-component gives $p=0$ and the remaining coordinates give $q=\sqrt3/2$, $\phi=\pi$. At this point put $W=X_\phi$ and $R=X^2-W$. The columns $W,R_\phi,R_c,R_p$ in the ordered quaternion basis are
\[
 \begin{pmatrix}
 c&0&-3&0\\
 0&0&0&-2\\
 -q&0&2q&0\\
 0&q&0&0
 \end{pmatrix}.
\]
The determinant is $-8q^2$. The loop map is $X(1+RW^{-1})X^{-1}$ and conjugation preserves orientation. The slice $(\partial_c,\partial_p)$ is positive with orbit first, so this orbit contributes $-1$. Each interval count therefore decreases by one from $(-1,2,-1)$.

The shifted determinant $1+t-t^4$ has imaginary part $-2\cos(5\theta/2)\sin(3\theta/2)$. At the good angles it is $1$, and when $t^5=-1$ it is $1+2\cos\theta$, negative only at $\pi$ among these five angles. Thus the determinant never vanishes and crosses the negative real axis only at $\pi$, downwards, giving one positive turn on $I_1$ and none on the other intervals. In both examples Lemma~\ref{lem:perturbation} permits regularization supported away from the fixed torus. Subtracting the windings gives free counts $(1,1,1)$ and $(-2,0,-2)$.
\end{proof}

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}